\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Curves over F3 with rational Jacobian groups killed by two},
 pdfauthor={Yihan Zhu},pdfsubject={Algebraic geometry over finite fields}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbf F}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\title{Curves over $\mathbf{F}_3$ with rational Jacobian groups\\ killed by two}
\author{Yihan Zhu}
\date{January 2027}
\begin{document}
\maketitle
\begin{abstract}
We classify the smooth projective geometrically connected curves of positive
genus over $\mathbf{F}_3$ whose rational Jacobian group is killed by two,
including those with trivial group. There are exactly thirteen isomorphism
classes over $\mathbf{F}_3$, with counts $3,5,3,1,1$ in genera one through five
and none in higher genus. The unique genus-five curve is a cyclic cubic cover
of an elliptic curve and has rational Jacobian group $(\mathbf{Z}/2\mathbf{Z})^5$.
A cyclotomic parametrization restricts the possible Frobenius polynomials.
We then use linear systems, quotient maps and finite enumerations to exclude
the remaining higher genera. Canonical divisors certify the group structure
in genus five. A bound on the third moment of the real Weil roots and an
explicit Artin--Schreier calculation prove uniqueness.
\end{abstract}

\section*{Introduction}
For a curve $C$ over a finite field, the Frobenius polynomial determines
the order of the rational group of its Jacobian $J_C$. Even when this
order is a power of two, detecting elements of order four can require
finer information. Gorodetsky~\cite[Question~1]{mo} asked which curves
have every rational divisor class of degree zero killed by two.
We answer the question over $\F_3$, allowing curves without rational points.

\begin{theorem}\label{thm:main}
Let $C/\F_3$ be a smooth projective geometrically connected curve of
genus $g\ge 1$ with $2J_C(\F_3)=0$. Then $g\le 5$. The numbers of
$\F_3$-isomorphism classes for $g=1,2,3,4,5$ are respectively $3,5,3,1,1$.
In genus five the unique class is the smooth projective model of
\[
 y^2=x^3-x^2-1,\qquad z^3-z=\frac{x^3+1}{y}+1.
\]
Its rational Jacobian group is $(\Z/2\Z)^5$ and its Frobenius polynomial is
\[
 (X^2-2X+3)(X^4-X^3-2X^2-3X+9)^2.
\]
\end{theorem}
Theorems~\ref{low:th} and~\ref{four:main} give equations for the other twelve
classes. Section~\ref{sec:replay} describes the computations and their verification.
\clearpage

\tableofcontents

\subsection*{Relation to earlier work}
Kadets and Keliher~\cite[Theorem~1.2]{kk} give an exponent bound which
implies $g\le6400$ here. The main problem is to pass from this finite
bound to an exhaustive list of curves. For quadratic function fields,
Madden~\cite{madden} and Bautista-Ancona, Diaz-Vargas and collaborators
\cite{badv,badl} studied ideal class groups under conditions on the
place at infinity. We work with the full degree-zero divisor class group.
Section~\ref{sec:low} compares all five genus-two entries with earlier
models and twists.

Our use of canonical models is related to enumerations over small fields
such as~\cite{fgh}. Huang~\cite[Part~II]{huang} gives a partial census
in genus five over $\F_3$, covering the curves outside the generic
stratum. Our result concerns the rational group and the exhaustion of
all genera. It makes no priority claim for individual curve equations.

\subsection*{Outline and notation}
Write $N_m=\#C(\F_{3^m})$, $J=J_C$ and $h=\#J(\F_3)$. We use
\emph{spectrum} for the factorization of the real Weil polynomial $R$
with multiplicities. The Frobenius polynomial is $P(X)=X^g R(X+3/X)$,
so $h=P(1)=R(4)$. An isogeny class can contain varieties with different
rational groups. We therefore test the group itself on the surviving models.

Sections~\ref{sec:criterion} and~\ref{sec:spectra} leave 59 spectra.
Sections~\ref{sec:low} and~\ref{sec:four} classify the curves of genus
at most four. In higher genus, following the quotient methods
of Howe and Lauter~\cite{hl,hlnew}, we construct integral multiples of
projectors from Frobenius. Sections~\ref{sec:obstructions}--\ref{sec:sharp}
reduce the list to one genus-five spectrum and force a degree-three map
to an elliptic curve. Sections~\ref{sec:cyclic} and~\ref{sec:uniqueness}
construct the curve and prove that every such cover satisfying the group
condition gives the same class.
\clearpage

\section{Integral criterion and cyclotomic parametrization}\label{sec:criterion}
We first work at the level of isogeny classes. The arithmetic of
abelian varieties with small groups of rational points was studied by
Madan and Pal~\cite{mp}. We use the Honda--Tate description of simple
isogeny classes~\cite{ht} and the following criterion for the group.
\begin{theorem}\label{criterion:q3}
Over \(\F_3\), the simple isogeny classes which contain a representative
\(A\) satisfying \(2A(\F_3)=0\) are exactly the Honda--Tate classes of
the following \(3\)-Weil numbers. For any root of unity \(\zeta\), solve
\[
 v^2-(6+\zeta+\zeta^{-1})v+4=0,\qquad t=4-v,
 \qquad \alpha^2-t\alpha+3=0.
\]
An arbitrary isogeny class admits such a representative if and only if
all of its simple factors are in this list. Repetitions are permitted.
\end{theorem}
\subsection{The integral Weil-number criterion}
Let \(\pi\) be the \(q\)-power Frobenius of \(A/\F_q\).
The map \(1-\pi\) is a separable isogeny with geometric kernel
\(A(\F_q)\). Thus
\[
 2A(\F_q)=0 \quad\Longleftrightarrow\quad
 \eta=2(1-\pi)^{-1}\in\operatorname{End}_{\F_q}(A). \tag{1.1}\label{eq:1-1}
\]
Indeed, the kernel is finite \'etale, so killing its geometric points
kills the kernel as a group scheme. The quotient property then factors
\([2]\) through \(1-\pi\). For even group order this is the \(d=2\)
case of Marseglia and Springer~\cite[Lemma~5.4]{ms}. Their
Proposition~5.5 passes to a maximal endomorphism order. For squarefree
isogeny classes of nontrivial power-of-two order, compare also their
Theorem~5.7. We give a direct construction allowing arbitrary multiplicities.

\begin{lemma}\label{criterion:iso}
An isogeny class over \(\F_q\) contains a representative satisfying
\eqref{eq:1-1} if and only if \(2/(1-\alpha)\) is an algebraic integer for
every Frobenius eigenvalue \(\alpha\) of the class.
\end{lemma}
\begin{proof}
Actual endomorphisms are integral over \(\Z\). Conversely, by
semisimplicity of Frobenius in the rational endomorphism algebra,
the minimal polynomial of \(\eta\) is a product of distinct minimal
polynomials of the indicated \(2/(1-\alpha)\). Thus \(R=\Z[\eta]\)
is finite free over \(\Z\). Choose a basis \(r_1,\ldots,r_l\)
and positive integer \(N\) clearing their denominators.
The map \(A\to A^l,\ a\mapsto((Nr_i)a)_i\) has finite kernel
since a \(\Z\)-linear combination of its components is \([N]\).
Its image \(B\) is an abelian subvariety isogenous to \(A\).
Let \(f:A\to A^l\) be this map and write
\(r_i\eta=\sum_j M_{ij}r_j\) with \(M_{ij}\in\Z\).
Then \(Mf=f\eta\) in the rational homomorphism space. Choose
\(m>0\) with \(m\eta\in\operatorname{End}_{\F_q}(A)\). We have
\([m]M(B)=f((m\eta)(A))\subset B\). Multiplication by \(m\) on
the abelian subvariety \(M(B)\) is surjective, so \(M(B)\subset B\).
The restriction of \(M\) to \(B\) is thus the required endomorphism,
since the isogeny \(A\to B\) intertwines the two Frobenius maps.

\end{proof}
Write \(t=\alpha+\bar\alpha\), \(\bar\alpha=q/\alpha\), and
\[
 x=\frac4{q+1-t}=\frac2{1-\alpha}\frac2{1-\bar\alpha}.
\]
For every complex conjugate, \(t\) is real and
\[
 -2\sqrt q\le t\le2\sqrt q,\qquad
 \frac4{(\sqrt q+1)^2}\le x\le\frac4{(\sqrt q-1)^2}. \tag{1.2}\label{eq:1-2}
\]
By the lemma, \(x\) must be integral. The sum of the two factors
in the preceding product is \(2-(q-1)x/2\).
Hence in odd characteristic integrality of \(x\) is sufficient
as well, by the monic quadratic for \(2/(1-\alpha)\).
For even \(q\) the exact criterion is integrality of \(x/2\). Necessity follows from the sum and \(\gcd(q-1,2)=1\),
and sufficiency from the same quadratic. This includes real Weil numbers.
We will use Kronecker's fact that a totally real algebraic integer
\(z\) with all conjugates in \([-2,2]\) is \(\zeta+\zeta^{-1}\)
for a root of unity. Indeed a root of \(U^2-zU+1\) is
an algebraic integer with all conjugates of modulus one.

\subsection{The ternary parametrization}
For \(q=3\), set \(v=4-t\), \(x=4/v\). The criterion is
integrality of \(x\). All conjugates of \(v\) lie in
\([4-2\sqrt3,4+2\sqrt3]\), whose endpoints have product \(4\).
The function \(v+4/v\) ranges over \([4,8]\) on this interval.
Thus \(v+4/v-6\) is an algebraic integer with conjugates
in \([-2,2]\), so equals \(\zeta+\zeta^{-1}\).
Conversely for any root of unity the two roots of the displayed
quadratic for \(v\) are integral, real positive at all
embeddings, and lie in \([4-2\sqrt3,4+2\sqrt3]\)
(the middle coefficient ranges over \([4,8]\)). Their product
is four, so \(4/v\) is integral. The resulting \(\alpha\)
is an algebraic integer and all its conjugates have modulus
\(\sqrt3\) by its monic quadratic and \(|t|\le2\sqrt3\).
Honda--Tate and Lemma~\ref{criterion:iso} give the class and representative.
This proves Theorem~\ref{criterion:q3}. Over \(\F_2\) the exact criterion
reduces to integrality of \(2/(3-t)\).

\section{First finite spectral reduction}\label{sec:spectra}
\subsection{A list of 59 candidate spectra}

\begin{theorem}\label{spectra:main}
Let \(C/\F_3\) be smooth projective geometrically integral of genus \(g\ge1\).
If \(2J_C(\F_3)=0\), then \(g\le9\). Its Frobenius polynomial is among
the 59 products that survive the tests of this section. The ten possible
factors are listed in Tables~\ref{tab:pos} and~\ref{tab:zero}.

\end{theorem}
The following tests are necessary. Later sections address realizability
and the rational group structure of the surviving curves.

\subsection{A finite cyclotomic norm sieve}
For a Frobenius eigenvalue \(\alpha\), put \(t=\alpha+3/\alpha\),
\(v=4-t\), and \(x=4/v\). By Theorem~\ref{criterion:q3}, there is
a root of unity \(\zeta\) such that

\[
 v+4/v-6=s=\zeta+\zeta^{-1},\quad
 v^2-(6+s)v+4=0,\quad t=4-v. \tag{2.1}\label{eq:2-1}
\]
The two possible \(v\)'s are positive real at every embedding.
The simple isogeny class of each \(\alpha\) is determined by
Honda--Tate. Over the prime field \(\F_3\), the characteristic
polynomial of a simple abelian variety is its irreducible Weil
polynomial except for the real Weil number class
\((X^2-3)^2\)~\cite[Corollary~3.2]{dwk}.

By Kadets--Keliher \cite[Theorem 1.2]{kk}, the exponent \(e\) of
the rational group of a positive-genus Jacobian obeys
\[
 e\ge \frac{\sqrt g}{4\lceil\log_3(7g+1)\rceil}.
\]
With \(e\le2\), write \(k=\lceil\log_3(7g+1)\rceil\). Then
\(g\le64k^2\) and \(3^{k-1}<7g+1\le448k^2+1\).
For \(k=11\), \(3^{10}=59049>448(11)^2+1\). The inequality
persists for larger \(k\) by multiplying the left side by three,
which exceeds the growth factor of the right side. Thus \(k\le10\)
and \(g\le6400\).

If \(n=\operatorname{ord}\zeta\ge3\), \(\Q(s)\subseteq\Q(t)\)
has degree \(\varphi(n)/2\), at most the dimension of the simple
factor and hence at most \(g\). Thus \(\varphi(n)\le12800\).
There can be at most six distinct prime factors of \(n\) since
\(\prod_{p=2,3,5,7,11,13,17}(p-1)=92160\).
It follows that
\[
 n/\varphi(n)\le\prod_{p=2,3,5,7,11,13}p/(p-1)=1001/192,
 \qquad n\le66733. \tag{2.2}\label{eq:2-2}
\]

For \(n\ge3\), the quadratic \eqref{eq:2-1} splits over \(\Q(s)\) only if its
discriminant \(D=(s+2)(s+10)\) has square integer norm.
Let
\[
 R_n=N_{\Q(s)/\Q}(10+s)>0,\qquad
 N_{\Q(s)/\Q}(D)=\Phi_n(-1)R_n. \tag{2.3}\label{eq:2-3}
\]
The equality uses \(2+s=(1+\zeta)(1+\zeta^{-1})\). For
\(a=5+2\sqrt6\), \(a+a^{-1}=10\). Multiplying over all
\(n\)-th roots of unity gives
\[
 \prod_{\xi^n=1}(10+\xi+\xi^{-1})
   =a^{-n}(a^n-(-1)^n)^2
   =a^n+a^{-n}-2(-1)^n.
\]
The factors for \(\xi=1,-1\) are \(12,8\), respectively.
All others pair reciprocally. Therefore
\[
 U_n=\prod_{\substack{d\mid n\\ d\ge3}}R_d,\qquad
 U_1=U_2=1,\ U_3=9,\ U_4=10,\quad
 U_{n+2}=10U_n-U_{n-2}\quad(n\ge3).
 \tag{2.4}\label{eq:2-4}
\]
Indeed for odd \(n\), \(U_n=(a^{n/2}+a^{-n/2})/(2\sqrt3)\)
using \(a^{1/2}=\sqrt3+\sqrt2\). For even \(n\),
\(U_n=(a^{n/2}-a^{-n/2})/(4\sqrt6)\).
These formulas also verify the recurrence and initial values.
Thus \(R_n\) is recovered by exact multiplicative M\"obius inversion.

The supplied \texttt{scan\_norms.py} checks all 24,887 integers
\(3\le n\le66733\) with \(\varphi(n)\le12800\).
It first calculates the recurrence \eqref{eq:2-4} modulo \(p^{20}\) for
a fixed list of primes \(p\le101\). No \(U_n\) is zero modulo the
chosen prime power in these runs, so each residue determines
the exact \(p\)-valuation and the leading unit modulo \(p\).
By \eqref{eq:2-4}, subtract valuations and divide leading units modulo \(p\)
of proper divisor factors to recover those of \(R_n\).
Use \(\Phi_n(-1)=2\) for powers of two, \(\Phi_n(-1)=\ell\)
if \(n=2\ell^j\) for an odd prime \(\ell\), and \(1\) otherwise.
These standard evaluations follow directly from the
cyclotomic product formula. A candidate is discarded only
if \eqref{eq:2-3} has odd valuation or, for odd \(p\), its leading unit
is a nonsquare. The five candidates after these modular tests are
\(3,8,10707,38100,43344\). Computing the norms exactly and testing
for squares by integer square roots leaves only \(3,8\) in this range.

For \(n=3\) one has \(s=-1\), and \(v=1,4\). For \(n=8\),
the discriminant is \((2+3s)^2\) when \(s=\pm\sqrt2\),
so \(v=4+2s,2-s\) and \(t=-2s,2+s\).

\subsection{Ten simple Weil factor types}
The cases \(n=1,2\) give the real Weil class and trace-two
elliptic class, respectively. For the nonsplit cases of \eqref{eq:2-1},
the sum of the two real traces over any conjugate \(s\)
is \(2-s\). Taking the sum over primitive conjugate pairs gives
\(\varphi(n)-\mu(n)\). In particular this sum is positive.
All split factors for \(n=3,8\) have nonnegative trace sum,
as do \(n=1,2\). Since \(N_1=4-\sum t\ge0\), every factor
has trace sum at most four. In the nonsplit cases this
allows only \(n=4,6,10,12\). Indeed, if \(\varphi(n)\ge6\),
the sum is at least five. The possible \(\varphi(n)\le4\)
are checked directly. There are precisely the following
ten eligible factors, listed by real Weil polynomial \(R(t)\).
Their Frobenius polynomial is \(X^{\deg R}R(X+3/X)\).
\begin{table}[ht]
\centering
\begin{tabular}{llrrr}
\toprule
type&\(R(t)\)&genus contribution&trace sum&\(\log_2 h\)\\
\midrule
\(E_2\)&\(t-2\)&1&2&1\\
\(E_3\)&\(t-3\)&1&3&0\\
\(P_8\)&\(t^2-4t+2\)&2&4&1\\
\(P_4\)&\(t^2-2t-4\)&2&2&2\\
\(P_6\)&\(t^2-t-8\)&2&1&2\\
\(P_{10}\)&\(t^4-3t^3-11t^2+28t+16\)&4&3&4\\
\(P_{12}\)&\(t^4-4t^3-7t^2+40t-32\)&4&4&4\\
\bottomrule
\end{tabular}
\caption{Factors of positive trace. Here \(h=R(4)\) is the rational group order.}\label{tab:pos}
\end{table}
\begin{table}[ht]
\centering
\begin{tabular}{llrrr}
\toprule
type&\(R(t)\)&genus contribution&trace sum&\(\log_2 h\)\\
\midrule
\(E_0\)&\(t\)&1&0&2\\
\(S\)&\(t^2-12\)&2&0&2\\
\(Z_8\)&\(t^2-8\)&2&0&3\\
\bottomrule
\end{tabular}
\caption{Factors of trace zero.}\label{tab:zero}
\end{table}
Each factor in Table~\ref{tab:pos} has mean trace at least \(1/2\)
per dimension. These factors therefore have total dimension at most
eight. The trace bound leaves 20 multiplicity vectors, including the
zero vector. The traces of \(\pi^8\) per dimension for \(E_0,S,Z_8\)
are \(162,162,34\), respectively. Each eigenvalue has modulus \(\sqrt3\),
so the contribution from Table~\ref{tab:pos} is at least \(-162\)
per dimension. Thus \(N_8\ge0\) implies
\[
 g\le 8+\left\lfloor(3^8+1+162\cdot8)/34\right\rfloor=239.
\]
For each of the 20 vectors, the same inequality with its exact
eighth-power trace bounds all three multiplicities in Table~\ref{tab:zero}.

\subsection{Exact geometric exclusion tests}
We describe all tests used in the attached script
\texttt{enumerate\_strong.py}. Each is a necessary condition
for the curve in Theorem~\ref{spectra:main}.

\paragraph{Point and divisor counts.}
For a product Weil polynomial, compute
\(N_m=3^m+1-\operatorname{Tr}(\pi^m)\) by Newton's identities
from its individual factors. The number of closed places is
\[B_m=m^{-1}\sum_{d\mid m}\mu(d)N_{m/d},\]
which must be a nonnegative integer.
We test \(1\le m\le20\). Write \(A_d\) for the number of
effective rational divisors of degree \(d\). The zeta-function
identity gives
\[
 A_0=1,\qquad dA_d=\sum_{m=1}^d N_m A_{d-m}. \tag{2.5}\label{eq:2-5}
\]

\paragraph{The Chinese remainder theorem (CRT).}
On the principally polarized Jacobian, \(t=\pi+\pi^\dagger\)
and \(x=\eta\eta^\dagger\) are actual commuting symmetric endomorphisms
(the dagger denotes Rosati). For distinct factors \(i,j\), write
\(R_i,R_j\) for their real trace polynomials and \(Q_i,Q_j\) for
the minimal polynomials of \(x\), obtained by the substitution
\(t=4-4/x\) and making monic. If
\[
 \gcd(|\operatorname{Res}(R_i,R_j)|,
       |\operatorname{Res}(Q_i,Q_j)|)=1,
\]
their evaluation-kernel ideals in \(\Z[t,x]\) are comaximal,
by the two univariate resultant identities and B\'ezout over
\(\Z\). Form a graph on the distinct factors present with an edge
when this test does not establish comaximality. If the graph is disconnected, CRT yields a nontrivial integral
idempotent because the intersections of the ideals across the partition
are comaximal.
It maps to a symmetric idempotent on the Jacobian with eigenvalues
one and zero on the two sides. Such an idempotent splits the
principally polarized abelian variety. The two abelian factors
are orthogonal for the polarization, which is principal on each.
This contradicts indecomposability of the principal polarization
of a Jacobian of a smooth connected curve. Thus only connected
supports survive. A single factor is allowed.

\paragraph{Rational branch points.}
If \(g\ge2\) and at least two rational points exist, then
\(2P\sim2Q\) for distinct such points \(P,Q\) gives a separable
degree-two map to \(\mathbf P^1\). These points are ramified.
Thus the curve is hyperelliptic with a rational Weierstrass point.
Its geometric two-torsion is the even subsets of its \(2g+2\)
branch points modulo the full set. If there are \(r\) branch
orbits under Frobenius and at least one odd orbit, the fixed-space
dimension is \(r-2\). Indeed, a fixed class represented by a subset must
be unchanged or sent to its complement. The second alternative
is impossible on an odd orbit. Invariant subsets are unions of
orbits with the single even-size equation, modulo the full set.
The maximum possible number of orbits is bounded by filling the
available places of \(\mathbf P^1/\F_3\) in increasing degree
until the total degree exceeds \(2g+2\) (greedy selection maximizes
cardinality under the degree budget). This bounds the fixed-space
dimension. Under our exponent hypothesis that dimension equals
\(k=\log_2\#J(\F_3)\), computed from the product polynomial.

\paragraph{Castelnuovo--Severi and ramification.}
Two disjoint rational effective divisors \(D,E\) of equal degree \(d\)
satisfy \(2D\sim2E\). If at least one has a multiplicity not divisible
by three, the function of divisor \(2D-2E\) gives a separable map
\(f:C\to\mathbf P^1\) of degree \(2d\). For any odd \(m\)
coprime to \(d\) with at least two degree-\(m\) places, apply
the same construction to two distinct such places \(P,Q\).
If \(g>(2d-1)(2m-1)\), the Castelnuovo--Severi inequality
forces the two functions to factor through a common intermediate
curve of degree greater than one from \(C\). That degree divides
\(\gcd(2d,2m)=2\), so equals two. Its involution preserves
the divisor \(2P\), and thus permutes the odd-length Frobenius
orbit of \(P\), commuting with Frobenius. A commuting involution
of an odd cycle is trivial, so all geometric points of \(P\)
are ramified in the intermediate map and hence in \(f\).
This applies to every degree-\(m\) place, even though the
intermediate map may vary. Summing over the eligible \(m\)'s
and using Riemann--Hurwitz for \(f\) gives
\[
 \sum_{\substack{m\text{ odd},\ (m,d)=1,\ B_m\ge2\\
                   g>(2d-1)(2m-1)}} mB_m
       \ \le\ 2g+4d-2. \tag{2.6}\label{eq:2-6}
\]
The script uses the weaker inequality obtained by summing over
\(3\le m\le20\) and taking \(d\le6\). It enumerates multiplicity
partitions to detect disjoint \(D,E\) as above. For a related use
of doubled divisors see~\cite{kk}.

\paragraph{Linear systems and Castelnuovo.}
Suppose two disjoint effective degree-\(d\) divisors exist, with at least one having a
multiplicity prime to three (in particular this holds when \(B_d\ge2\)). Every rational
effective degree-\(d\)
divisor doubles to the same line bundle. The complete linear
system of this bundle has degree \(2d\), dimension \(r_{\rm act}\)
at least \(r\), where \(r\) is least with
\[
 A_d\le(3^{r+1}-1)/2.
\]
It is basepoint-free since the two disjoint effective divisors
give disjoint doubled divisors. Its map to projective space is
separable onto its image because the ratio of those sections
has a zero or pole order not divisible by three. Let \(Y\) be the normalization of the
image and \(\delta\) the map degree. Its image has degree
\(2d/\delta\ge r_{\rm act}\ge r\), so \(\delta\mid2d\).
For \(r\ge2\), Castelnuovo's classical genus bound gives
\[
 g_Y\le \Pi(2d/\delta,r),\qquad
 \Pi(D,r)=\tfrac12m(m-1)(r-1)+m\epsilon,\quad
 D-1=m(r-1)+\epsilon,\quad0\le\epsilon<r-1 .
\]
Using the lower dimensional bound \(r\) only weakens this
inequality. If \(\delta=1\) test \(g\le\Pi(2d,r)\).

If \(\delta>1\), the divisor \(2P\) for each degree-\(d\) place
is pulled back from a hyperplane section on \(Y\).
The image of its support is one place of degree \(j\mid d\),
with entire inverse-image support exactly \(P\). Its ramification
index \(e_P\) is one or two because the pullback multiplicity
is two. The degree identity yields \(\delta=e_P d/j\).
Different \(P\)'s give different image places. The unramified part
of \(dB_d\) is therefore at most \(\delta N_{d/\delta}(Y)\) if
\(\delta\mid d\), and zero otherwise.

The ramified contribution is at most \(2g-2+2\delta\) by
Riemann--Hurwitz, and can occur only when \(\delta\) is even and
\(\delta/2\mid d\). Thus a necessary condition is
\[
 dB_d\le
 \mathbf1_{\delta\mid d}\delta\bigl(3^{d/\delta}+1+
  2\Pi(2d/\delta,r)\lceil 3^{d/(2\delta)}\rceil\bigr)
 +\mathbf1_{\delta\ \mathrm{even},\ \delta/2\mid d}(2g-2+2\delta).
 \tag{2.7}\label{eq:2-7}
\]
If \(\delta=2\) and the image genus bound is zero, the source is
hyperelliptic, even if it has no rational Weierstrass point. The
same branch-orbit argument bounds \(k\) by \(r_b-2\) if some
branch orbit is odd, and by \(r_b\) if all \(r_b\) orbits are even.
In the latter case the invariant-class dimension increases by at
most one from the possible complement alternative. For the all-even
case use only even-degree places in the greedy orbit bound.
Test all possible \(\delta\), retaining the tuple if at least one
works, for each \(2\le d\le12\) with \(B_d\ge2\), and additionally
for \(d\le6\) whenever the disjoint-divisor partition test applies.
The rounded Weil term ensures all calculations are integral and
conservative.

\paragraph{Odd theta characteristics.}
Let \(W\) be the Frobenius-fixed subspace of \(J[2]\), \(\dim W=k\).
A symplectic transformation \(F\) fixes some quadratic refinement
\(q_0\). For a tentative refinement \(q\), the linear functional
\(q\circ F-q\) vanishes on \(\ker(F-1)\), hence is in the
image of the dual \(F-1\), so a linear shift makes it invariant.
All invariant refinements are \(q_0+\langle w,-\rangle\) for \(w\in W\).
Their Arf invariants differ from that of \(q_0\) by \(q_0(w)\).
The Gauss-sum imbalance of the restriction of \(q_0\) to \(W\)
is zero if nontrivial on the radical. Otherwise it has absolute
value \(2^{(k+\dim\operatorname{rad} W)/2}\le2^g\), by the
standard nondegenerate quadratic Gauss sum and
\(\dim\operatorname{rad}W\le2g-k\).
Thus there are at least \((2^k-2^g)/2\) invariant odd refinements.
By Riemann--Mumford \cite{mumford}, these correspond to rational
odd theta characteristics. Each has a rational effective divisor
since the Brauer group of a finite field vanishes. Consequently
\[
 A_{g-1}\ge 2^{k-1}-2^{g-1}\qquad (k>g). \tag{2.8}\label{eq:2-8}
\]
This is the final divisor-count test.

\subsection{Enumeration and the genus-ten exclusion}
The exact computation gives the following counts.
\[
\begin{array}{lrr}
\toprule
\text{test completed}&\text{remaining products}&\text{maximal genus}\\
\midrule
\text{closed places through degree 20}&13000&104\\
\text{integral CRT}&9512&100\\
\text{branch and ramification tests}&744&65\\
\text{complete linear system tests}&60&10\\
\text{theta-characteristic test}&60&10\\
\text{plane sextic exclusion below}&59&9\\
\bottomrule
\end{array}
\]
The full 60-polynomial intermediate list appears in
\texttt{strong-output.log}. We exclude its only genus-ten entry,
\(P_{12}E_0^2 S Z_8\), as follows.

For the genus-ten candidate, \(N_1=N_2=0\), \(N_3=36\),
so \(B_3=A_3=12\). The system \(|2P|\) for degree-three \(P\)
is basepoint-free of degree six, dimension at least two.
The only nonbirational degrees compatible with nondegeneracy
are two and three. Degree two is impossible by
\(3B_3=36>2g+2=22\). Degree three would send each degree-three
place unramified to a distinct rational place of a conic,
so at most four such places are possible. Hence the map is
birational. Dimension three or more would give genus at most
four by Castelnuovo. Dimension two gives a plane sextic of
arithmetic genus ten. As the genus of its normalization is ten,
the image is smooth and the map is an isomorphism.

Each of the twelve degree-three places \(P\) is the doubled
intersection divisor \(2P\) of a rational line with the sextic.
These lines are distinct. There are thirteen rational lines in
\(\mathbf P^2(\F_3)\). Take the remaining one to be the line at
infinity by a projective transformation. The defining homogeneous
sextic has no rational zero. On each of the twelve affine rational
lines it restricts to a scalar times the square of a monic
irreducible cubic in an affine parameter. Its value at each
rational point on such a line is the scalar (a nonzero square
in \(\F_3\) is one and projective values are well defined since
the degree is even). The incidence of these lines connects all
rational points of the plane. Any two affine points lie on
a common line, and every point at infinity lies on affine lines.
Scale the sextic so these values are all one.

Put \(A=x^3-x,B=y^3-y\). Its affine polynomial has total degree
at most six and takes the value one on the rational \(3\)-by-\(3\)
grid. Polynomial division first by \(A\), then by \(B\),
gives
\[
 f=1+A U+B V,\qquad \deg U,\deg V\le3 .
\]
Indeed the remainder of \(f-1\) has degree at most two
in each variable and vanishes on the entire grid, so is zero.
On any horizontal line \(y=b\), \(U(x,b)\) is the quotient
\((c(x)^2-1)/(x^3-x)\) for a monic irreducible cubic \(c\),
one of eight choices. The same argument determines \(V(a,y)\) on
vertical lines.
Interpolate the three restrictions for \(U\) in \(y\)
with degrees at most two in \(y\), retaining total degree
at most three. The difference from any other solution of
total degree at most three is a scalar multiple of \(B\).
Similarly recover \(V\) modulo \(A\).
The full polynomial is therefore enumerated by two finite
interpolated families and the additional scalar \(kAB\).
The tests on the other six affine lines (slopes one and two)
require the same monic irreducible cubic squares. The exact
script \texttt{sextic.py} finds 170 allowable interpolation
members for each direction and 144 resulting sextic polynomials
after all tests. The independent direct point-counting script
\texttt{sextic\_counts.py} gives zero \(\F_9\)-points
and 81 \(\F_{27}\)-points for each of these 144 homogeneous
sextics. It uses explicit fields \(\F_3[u]/(u^2+1)\) and
\(\F_3[u]/(u^3+2u+1)\), whose irreducibility is immediate
by absence of roots. This contradicts \(N_3=36\), without
needing any additional smoothness test on the candidate polynomials.
The genus-ten case is excluded, finishing Theorem~\ref{spectra:main}.

\clearpage
\section{Classification in genera one through three}\label{sec:low}
\subsection{The eleven low-genus models}

\begin{theorem}\label{low:th}
The following table lists, up to \(\F_3\)-isomorphism, every curve
of genus one, two, or three such that \(2J_C(\F_3)=0\).
Each hyperelliptic equation denotes its smooth projective model.
The last column gives \(\#J_C(\F_3)\).
\[
\begin{array}{cll}
\toprule
g & \text{equation}& h\\
\midrule
1&y^2=x^3-x&4\\
1&y^2=x^3-x-1&1\\
1&y^2=x^3-x^2-1&2\\
\midrule
2&y^2=x-x^5&8\\
2&y^2=x+x^3+x^4-x^5&4\\
2&y^2=x-x^3-x^4+x^5-x^6&4\\
2&y^2=-(1+x^2+x^4+x^6)&4\\
2&y^2=-1+x+x^3+x^4+x^5-x^6&2\\
\midrule
3&y^2=-1+x^2+x^3-x^7-x^8&8\\
3&x^4-x^3z-x^2y^2+xz^3+y^4=0&16\\
3&x^4+x^2y^2-x^2yz-x^2z^2-y^4+y^3z+z^4=0&8\\
\bottomrule
\end{array}
\]
No hyperelliptic curve of genus \(g\ge4\) satisfies the group condition.

\end{theorem}

\paragraph{Comparison with earlier genus-two lists.}
Number the five genus-two models in Theorem~\ref{low:th} in table order.
Examples~14, 12, and~13 in the preprint by Bautista-Ancona and
Diaz-Vargas~\cite{badv} give models~1, 2, and~3, respectively, on replacing
the original coordinates \((u,Y)\) by \((-x,y)\), \((x,y)\), and \((-1/x,y/x^3)\).
Model~4 is the nontrivial quadratic twist of the entry of type \(222\)
in Maisner and Nart~\cite[Table~3]{mn}.
Their three quadratic factors multiply to \(1+x^2+x^4+x^6\).
Multiplication by the nonsquare \(-1\) changes the number of
\(\F_3\)-points from eight to zero, so the two curves represent distinct
\(\F_3\)-isomorphism classes even though their branch sets agree.
Model~5 already occurs in Le Brigand's classification of divisor class
number two~\cite{lebrigand}. Ballet and Le Brigand~\cite[Prop.~8, preprint]{bl}
give the equation \(Y^2=2(u^2+1)(u^4+2u^3+u+1)\), which becomes
model~5 under \(u=x+1\) and \(Y=y\).

\subsection{Hyperelliptic branch orbits and the genus bound}
For an odd-characteristic hyperelliptic curve of genus \(g\),
the geometric two-torsion is the vector space of even
subsets of the \(2g+2\) branch points modulo the full set.
Suppose their Frobenius cycles have lengths \(d_1,\ldots,d_r\).
A fixed class is represented by a subset either fixed by the
permutation or sent to its complement. If any \(d_i\) is odd,
the complement alternative is impossible. The invariant
subsets are unions of cycles, with one nontrivial even-size
equation. Modulo the full set the dimension is \(r-2\).
If all cycles are even, invariant subsets modulo the full
set give dimension \(r-1\). The complement alternative occurs
precisely when \(g+1\) is even, since alternating subsets on
each cycle have size \(d_i/2\), with total \(g+1\). Hence
\[
 \dim J[2](\F_3)=
 \begin{cases}
 r-2,& \text{some }d_i\text{ odd},\\
 r-1+\mathbf1_{g\ \mathrm{odd}},&\text{all }d_i\text{ even}.
 \end{cases} \tag{3.1}\label{eq:3-1}
\]

For a curve of genus \(g\ge2\) with the given exponent condition,
any two distinct rational points \(P,Q\) satisfy \(2P\sim2Q\),
which gives a degree-two map whose two indicated points
are ramified. For a hyperelliptic curve this is its unique
hyperelliptic pencil. If it has at least two rational points,
every rational point is therefore ramified by pairing it with
another rational point. If it has at most one, the unramified
rational fibres contain either zero or two rational points.
In all cases the number of degree-one branch orbits is
\(N_1=\#C(\F_3)\). The hyperelliptic quotient is \(\mathbf P^1\)
because every smooth genus-zero curve over a finite field has
a rational point.

For each spectrum remaining in Section~\ref{sec:spectra}, we enumerate branch
orbit counts \(b_d\) satisfying
\[
 b_1=N_1,\qquad \sum db_d=2g+2,\qquad
 0\le b_d\le d^{-1}\sum_{j\mid d}\mu(j)(3^{d/j}+1).
\]
The upper bound counts distinct closed points of degree \(d\) on
the quotient. Under the exponent condition \eqref{eq:3-1} must equal
\(\log_2 h\), with \(h\) the Weil-polynomial value at one.
The attached \texttt{branch\_filter.py} checks the 59 spectra.
Only eight products are compatible, five in genus two and
three in genus three. In particular genus at least four is
excluded for hyperelliptic curves. This is only a necessary
spectrum test. The actual curve enumeration below separately
tests all models in the two remaining genera.

\subsection{Exact hyperelliptic enumeration}
In odd characteristic a hyperelliptic curve of genus \(g\ge2\)
over \(\F_3\) has a model \(y^2=f(x)\), where \(f\) is a
squarefree polynomial of degree \(2g+1\) or \(2g+2\). The
nonzero leading coefficient is either one or minus one.
Equivalently this is a degree-\(2g+2\) binary form with no
repeated geometric root. The branch point at infinity is
included exactly for degree \(2g+1\). All models are covered
because the quotient is a conic split over \(\F_3\).
Two such forms determine isomorphic curves over \(\F_3\)
if and only if they differ by a \(\mathrm{GL}_2(\F_3)\)
change of variables and multiplication by a square scalar.
Indeed any curve isomorphism induces an isomorphism of
the unique hyperelliptic quotient. After lifting the
projective transformation to a matrix, the ratio of the
two homogeneous forms is a constant, and lifting the
double cover requires that constant to be square. The
degree is even, so scaling the matrix causes only a
square scalar. Here the only nonzero square is one.

For each model we count points over \(\F_{3^m}\), \(1\le m\le g\)
using the quadratic character, including the one ramified point
at infinity in odd degree, and \(1+\chi(f_{\rm lead})\)
points at infinity in even degree. Newton's identities
and reciprocal symmetry determine the Weil polynomial and
its value \(h\) at one. Only powers of two survive.
The branch cycle distribution is computed by the exact
degrees of \(\gcd(f,x^{3^j}-x)\), removing contributions
from proper divisors of \(j\), and adding the infinity
branch if present. Formula \eqref{eq:3-1} then gives the rank \(k\).
We retain a curve if and only if \(2^k=h\).
We canonicalize the binary coefficient vectors under every
invertible two-by-two matrix over \(\F_3\).

The script \texttt{hyperell.py} checks 1296 squarefree
models in genus two and 11664 in genus three. It finds
respectively five and one distinct isomorphism classes as
given in Theorem~\ref{low:th}. Their point counts are
\[
\begin{array}{c|rrr|r}
\toprule
\text{genus/model in table order}&N_1&N_2&N_3&k\\
\midrule
2/1&4&6&-&3\\
2/2&3&5&-&2\\
2/3&2&10&-&2\\
2/4&0&14&-&2\\
2/5&0&10&-&1\\
3/1&0&12&24&3\\
\bottomrule
\end{array}
\]
The only genus-three hyperelliptic curve satisfying the group condition
has no rational point. The same three point counts occur on other
curves with smaller rational two-torsion, which must also be considered
as possible unramified quotients in Section~\ref{sec:order}.

As a check of the earlier suggestion in \cite{mo}, the
same arithmetic gives for \(y^2=x^9-x\) the point counts
\(4,10,28,10\) over the first four extensions, Weil polynomial
\(X^8-18X^4+81\) and \(h=64\). Its branch set consists of
the nine elements of \(\F_9\) and infinity, giving four
fixed branch points and three two-cycles. Formula \eqref{eq:3-1}
gives \(k=5\), so only 32 of the 64 rational classes are killed by two.

\subsection{Elliptic curves}
Over \(\F_3\), completing the square gives a model
\(y^2=x^3+a_2x^2+a_4x+a_6\). Smoothness is the separability
of the cubic. Isomorphism of these completed-square
Weierstrass equations is determined by
\(x=u^2x'+r,\ y=u^3y'\) with \(u\in\F_3^\times\),
\(r\in\F_3\). Thus translations suffice. All genus-one
curves over a finite field have a rational point, and changing
the chosen origin does not alter the underlying isomorphism
class. The script \texttt{elliptic.py} tests the 27 cubics,
counts points and two-torsion roots, and deduplicates under
translations. Orders one and two automatically satisfy the
condition. For order four all three roots must be rational. This
gives exactly the three rows in the theorem.

\subsection{Plane quartic enumeration}
A nonhyperelliptic genus-three curve is canonically embedded
as a smooth plane quartic over \(\F_3\). If its rational
Jacobian is killed by two, it has at most one rational
point, since two would give a degree-two pencil.
From the complete necessary list of spectra in Section~\ref{sec:spectra}
the allowed point-count triples \((N_1,N_2,N_3)\) for this
case must belong to the following list.
\[
 (1,19,28),\quad(1,7,22),\quad(0,12,24),\quad(0,2,12).
 \tag{3.2}\label{eq:3-2}
\]
We enumerate homogeneous quartics by their values on the
13 points of \(\mathbf P^2(\F_3)\), using one nonzero
coordinate normalized to one. These values are independent
of scaling the projective representative because the degree
is four. For each prescribed evaluation pattern with
zero or one zero, all other entries are \(1\) or \(-1\).
Normalize its first nonzero value to one by scaling the
whole defining polynomial. The projective linear group
acts by permuting these positions. Normalize the first nonzero
value again after each permutation. We generate the entire
group action using coordinate swaps, the shear
\(x\mapsto x+y\), and \(x\mapsto-x\), which generate all
elementary matrices and the determinant scaling.
An exact breadth-first orbit traversal gives 42 pattern
representatives.

For each representative, solve the 13-by-15 linear system
over \(\F_3\) mapping quartic coefficient vectors to values.
Its rank is 12. The script enumerates every solution of
the three-free-variable affine space when it is consistent,
so no quartic with the required number of rational points
is omitted. Normalize each coefficient vector by its
first nonzero coefficient. Evaluate it on all projective
points of \(\F_9,\F_{27}\) and retain only \eqref{eq:3-2}.
Deduplicate using the same group generators acting on
coefficient vectors. Every projective equivalence of
smooth plane quartics is precisely an isomorphism, since
the embeddings are canonical. Finally check smoothness
by requiring the ideals of the polynomial and its three
partial derivatives to be the unit ideal on each of the
three standard affine charts. Exact Gr\"obner bases over
\(\F_3\) verify this. All seven resulting models are smooth.

For clarity, the next table gives all seven coefficient
vectors using the monomial order \(x^i y^j z^{4-i-j}\)
with \(i=0,\ldots,4,\ j=0,\ldots,4-i\). Entries are
written as strings of digits in \(\F_3\).
\[
\begin{array}{cclr}
\toprule
&\text{coefficient string}&(N_1,N_2,N_3)&h\\
\midrule
1&000011000002201&(1,19,28)&16\\
2&001011000001202&(1,7,22)&8\\
3&001011001001222&(1,7,22)&8\\
4&000011010210212&(1,7,22)&8\\
5&001011000100201&(1,7,22)&8\\
6&100120000221001&(0,12,24)&8\\
7&100120010101201&(0,2,12)&4\\
\bottomrule
\end{array}
\]
The machine-readable vectors in \texttt{quartic-output.log}
and \texttt{quartic-candidates.log} are produced directly
by the enumeration. The point counts determine the Weil
polynomial and \(h\), but the rational group need not be
elementary abelian, so a separate torsion test is required.

\subsection{The rational bitangent torsion test}
For a smooth plane quartic in odd characteristic, its 28 odd
theta characteristics correspond Galois-equivariantly to its
28 geometric bitangent lines, including hyperflexes. The
restriction of its quartic equation to such a line is a
nonzero scalar times a quadratic square. The zeros of the
quadratic are the degree-two contact divisor, including
multiplicity in the hyperflex case. Over a finite field,
all rational bitangents are therefore enumerated by checking
the square criterion up to scalar on every rational line.
Under the Riemann--Mumford correspondence \cite{mumford},
the theta characteristics are the quadratic refinements of
the Weil form on \(J[2]\). The fixed refinements form a torsor of cardinality \(2^k\) where
\(k=\dim J[2](\F_3)\). The number of fixed odd refinements
is therefore at most \(2^k\).

For the seven curves the numbers of rational bitangents over
successive fields are as follows (\texttt{bitangents.py}).
\[
\begin{array}{crrrr}
\toprule
&\F_3&\F_9&\F_{27}&\F_{81}\\\midrule
1&10&10&28&10\\
2&2&2&2&10\\
3&2&2&2&10\\
4&4&10&16&10\\
5&0&2&6&10\\
6&6&8&6&28\\
7&1&1&4&1\\
\bottomrule
\end{array}
\]
Entry 1 has order sixteen and ten rational odd refinements,
so \(k\ge4\) and in fact \(k=4\), which proves it satisfies
the exponent condition. Likewise entry 6 has order eight
and six rational odd refinements, giving \(k=3\).
For entries 2--5, of order eight, the characteristic
polynomial modulo two is \((X-1)^6\), by their point counts.
If the rank were three, the six-dimensional unipotent
matrix would have three Jordan blocks, hence largest block
at most four. Its fourth power would be the identity,
fixing all 28 quadratic refinements of odd parity.
This contradicts ten rational bitangents over \(\F_{81}\).

For the last entry the preceding counts are not sufficient.
We recover the full two-torsion action using contact divisors.
Let \(D_i\) be the degree-two contact divisor of its \(i\)-th
geometric bitangent. For distinct \(i,j\), the difference
\([D_i-D_j]\) is a nonzero element of \(J[2]\).
For two unordered pairs \(\{i,j\},\{k,l\}\) with four
distinct indices, equality of the two differences is
equivalent to \(D_i+D_j+D_k+D_l\sim2K_C\), using
\(2D_m\sim K_C\). This is equivalent to a conic containing
their contact divisors scheme-theoretically. Restriction
\(H^0(\mathbf P^2,\mathcal O(2))\to H^0(C,2K_C)\)
is an isomorphism (both sides have dimension six, and no
nonzero quadric contains the quartic). Distinct bitangent
lines cannot share a contact point because a smooth point
has a unique tangent line. Thus their contact divisors are
disjoint, and a conic containing each of them cuts exactly
their degree-eight sum by B\'ezout.

On a bitangent line, containment is tested by requiring the
binary quadratic restriction of the conic to be a scalar
multiple of its contact quadratic. This includes the zero
restriction. It imposes two linear equations on the six
coefficients of the conic, including a double zero for a
hyperflex because polynomial divisibility respects its
scheme multiplicity. For four lines the rank of the eight
linear equations is less than six exactly when a nonzero
conic exists. Pairs sharing an index have unequal differences
unless identical. Thus pair-equivalence is computable
entirely by finite-field linear algebra.

The script \texttt{last\_rank.py} works over
\(\F_3[u]/(u^6+u^5+u^4+1)\), verifying irreducibility by
trial monic factors of degrees at most three, and enumerates
all rational lines there. It finds 28 contact quadratics.
The 378 unordered pairs partition into exactly 63
equivalence classes of size six under the conic test.
These represent every nonzero geometric two-torsion point
(since there are 63 such points, and equivalence is exactly
equality). Apply the coefficientwise cube to lines and
the induced permutation to pair classes. Exactly one nonzero
class is fixed. Thus the rational two-torsion has order two,
which excludes this candidate of group order four.

The two surviving plane quartics are entries 1 and 6. Expanding
their coefficient vectors gives the equations in
Theorem~\ref{low:th}. Together with the hyperelliptic enumeration
this proves the genus-three classification.

\section{Classification in genus four}\label{sec:four}
\subsection{The unique genus-four curve}
\begin{theorem}\label{four:main}
If \(C/\F_3\) is a smooth projective geometrically integral curve of
genus four satisfying \(2J_C(\F_3)=0\), then it is isomorphic
over \(\F_3\) to the complete intersection in
\(\mathbf P^3\) defined by the equations
\[
 \begin{split}
 xy-z^2&=0,\\
 w^3-wx^2-wy^2+wz^2+x^3-x^2z-xz^2+y^3+y^2z&=0.
 \end{split}
\]
Conversely this complete intersection is smooth of genus four
and has rational Jacobian group \((\mathbf Z/2\mathbf Z)^4\).
\end{theorem}

\subsection{Six necessary spectra}
The preceding Section~\ref{sec:spectra} produces a necessary list of
59 Weil polynomials for all ternary curves satisfying the exponent
condition. The hyperelliptic classification in Section~\ref{sec:low}
excludes every hyperelliptic curve of genus at least four.
We refine the earlier finite test by removing every option with a
degree-two map to a genus-zero curve in that genus range. A genus-zero
curve over a finite field is rational. Also remove any curve with
at least two rational points (doubling their difference gives a
degree-two map). The script \texttt{filter.py} implements these
small refinements of the earlier exact tests, and leaves the
following six genus-four spectra. Here the real Weil polynomial
\(R(t)\) corresponds to the Frobenius polynomial \(X^4R(X+3/X)\).
The notation is identical to Section~\ref{sec:spectra}.
\[
\begin{array}{llrr}
\toprule
\text{type}&R(t)&(N_1,N_2,N_3,N_4)&h\\\midrule
P_{12}&t^4-4t^3-7t^2+40t-32&(0,4,36,80)&16\\
P_{10}&t^4-3t^3-11t^2+28t+16&(1,3,13,63)&16\\
P_8Z_8&(t^2-4t+2)(t^2-8)&(0,6,24,82)&16\\
E_3E_0S&(t-3)t(t^2-12)&(1,1,28,37)&16\\
E_3P_6E_0&(t-3)(t^2-t-8)t&(0,8,12,80)&16\\
E_2^2S&(t-2)^2(t^2-12)&(0,2,48,74)&16\\
\bottomrule
\end{array}
\]
All six have rational group order 16. Thus the required
two-torsion dimension is exactly four.

\subsection{Complete canonical orbit enumeration}
Every nonhyperelliptic smooth genus-four curve has a canonical
complete intersection model in \(\mathbf P^3\) of a quadric and a
cubic. The unique quadric has rank three or four, because the
canonical curve is nondegenerate and geometrically integral.
Over \(\F_3\) the three types can be written
\[
 Q_{\mathrm{sp}}=xy-zw,\qquad
 Q_{\mathrm{ns}}=xy-z^2-w^2,\qquad Q_{\mathrm{co}}=xy-z^2 .
\]
For each type the cubic is defined modulo a linear multiple of \(Q\),
and up to scalar. The degree-three monomials not divisible by \(xy\)
give a 16-dimensional coefficient space after reducing each \(xy\) factor
using the defining quadric relation. Because every curve isomorphism
induces a projective transformation of its canonical embedding and
hence preserves the unique quadric, isomorphism is exactly the
action of its linear similitude group on this cubic coefficient
space, followed by reduction and normalization by scalar.

The attached script \texttt{genus4.py} enumerates the similitude
groups explicitly. For nondegenerate quadrics the reflections in
anisotropic vectors generate the orthogonal group by
Cartan--Dieudonn\'e. One similitude of multiplier \(-1\) is added.
For the split form one can use \((x,z)\mapsto(-x,-z)\).
For the nonsplit form use \(x\mapsto-x\) and
\((z,w)\mapsto(z-w,z+w)\), which multiplies the norm \(z^2+w^2\)
by \(-1\). For the cone, the group preserves its radical line.
On the nonsingular three-dimensional quotient the multiplier
must be a square by taking determinants, hence is one.
Reflections generate the orthogonal quotient, and the maps
\(w\mapsto w+L(x,y,z)\) and \(w\mapsto-w\) generate the kernel.
Taking matrix closure gives respectively \(2304,2880,2592\)
invertible matrices. A greedy closure step chooses six
generators for each.

To avoid searching all cubic coefficient vectors, enumerate
their values on the rational points of the corresponding quadric
(\(16,10,13\) points respectively). Use the first nonzero coordinate
of each projective point as one. A similitude permutes those
points and multiplies the value by its projective normalization
scalar cubed, i.e.\ by that scalar itself. This signed permutation,
followed by scaling the whole evaluation vector so its first
nonzero entry equals one, gives precisely the action on value
patterns. Retain patterns with zero or one zero entry. For the
cone the vertex is required not to be a zero (otherwise the
complete intersection would be singular there). All other
entries are \(1\) or \(-1\). Breadth-first traversal gives
302, 13, and 80 normalized value-pattern orbit representatives.
For every representative solve the linear system mapping cubic
coefficients to these values. The respective evaluation ranks
are 16, 10, and 12. All consistent solutions are enumerated, so
the search covers every candidate cubic up to isomorphism.

Evaluate each solution on the points of the quadric over
\(\F_9,\F_{27},\F_{81}\), discarding by the six allowed
point-count tuples. Deduplicate the survivors by the
explicit similitude generators acting on reduced coefficient
vectors. Check smoothness by testing, on all four standard affine
charts, that the ideal generated by the quadric, cubic and
all two-by-two minors of their Jacobian matrix is the unit
ideal. This is the Jacobian criterion, and the exact
Gr\"obner computations also test geometric smoothness
since they are over the ground field. A smooth complete
intersection of positive dimension in projective space is
geometrically connected (the Koszul resolution gives
\(H^0(\mathcal O_C)=\F_3\) after base change), so it is
geometrically integral. Adjunction gives genus four and
canonical embedding. Thus the test neither retains reducible
smooth extraneous components nor discards a genuine curve.

The exact enumeration produces no split candidates, six nonsplit
and ten cone candidates, all smooth and pairwise nonisomorphic.
Their cubic coefficient strings appear below in the monomial
order \(x^iy^jz^kw^{3-i-j-k}\), \(i,j,k\) increasing, \(i+j+k\le3\),
omitting \(i,j>0\). Each string is read as digits in \(\F_3\).
\[
\begin{array}{rlll}
\toprule
 &Q&\text{coefficient string}&(N_1,N_2,N_3,N_4)\\\midrule
1&\mathrm{ns}&0000011001202001&(0,6,24,82)\\
2&\mathrm{ns}&0001001121111101&(1,3,13,63)\\
3&\mathrm{ns}&0001000110001202&(1,3,13,63)\\
4&\mathrm{ns}&0000011012021121&(1,3,13,63)\\
5&\mathrm{ns}&0001001102002222&(0,4,36,80)\\
6&\mathrm{ns}&0001110202212102&(0,6,24,82)\\
7&\mathrm{co}&1000000211220202&(0,4,36,80)\\
8&\mathrm{co}&1000000211201222&(0,6,24,82)\\
9&\mathrm{co}&1000010001100022&(1,1,28,37)\\
10&\mathrm{co}&1000100012112112&(0,6,24,82)\\
11&\mathrm{co}&1000100112101122&(0,4,36,80)\\
12&\mathrm{co}&1000110021220222&(1,3,13,63)\\
13&\mathrm{co}&1000110102220111&(0,4,36,80)\\
14&\mathrm{co}&1000000010001212&(1,1,28,37)\\
15&\mathrm{co}&1010000211000221&(0,8,12,80)\\
16&\mathrm{co}&1010000211002221&(0,2,48,74)\\
\bottomrule
\end{array}
\]

\subsection{Counting rational odd theta characteristics}
For a genus-four nonhyperelliptic curve, an odd theta characteristic
\(D\) has degree three and \(h^0(D)=1\). Indeed, Clifford's theorem bounds
\(h^0(D)\le2\), and odd parity implies one. The unique effective
divisor of its class determines the unique canonical plane
section \(2D\). Conversely, a plane cutting a divisor all of
whose multiplicities are even gives a theta characteristic
by dividing by two. We now explain which of these are odd.

On a nonsingular quadric a degree-three pencil on \(C\)
is one of the two ruling pencils. They are distinct and
their sum is \(K_C\) (the canonical hyperplane).
For completeness, if \(D\) is a divisor of a degree-three
pencil, Riemann--Roch gives \(h^0(K_C-D)=2\), so in the
canonical embedding the divisor \(D\) spans a line.
The line meets the quadric in a degree-three subscheme
and hence lies entirely in it. The family of lines must
be a ruling. The two pencils cannot coincide, since their
associated lines would then share the same general
degree-three divisor. Consequently \(2D\sim K_C\)
cannot occur for such a pencil on the nonsingular quadric.
All effective theta characteristics there have \(h^0=1\).
For the cone there is a unique ruling, giving one degree-three
pencil \(D\) with \(2D\sim K_C\). A tangent plane along one
of the ruling lines cuts twice that line. This is the only
effective even theta characteristic by the same line argument.
The curve avoids the cone vertex. A plane through the vertex
cuts either two distinct ruling lines (each cutting degree
three on the curve, with disjoint contact support away
from the vertex, so the total divisor cannot be everywhere
even), or a double ruling (which yields the even theta
characteristic). Therefore all planes through the cone
vertex can and must be skipped when counting odd theta
characteristics. For every other plane, the resulting divisor
is odd precisely when its intersection multiplicities are all even.

The script \texttt{tritangents.py} tests all rational planes over
the indicated field. If the plane conic is nonsingular, it has
a rational point and admits a quadratic parametrization by
\(\mathbf P^1\). Restrict the cubic to this parametrization.
The result is a binary sextic. All its geometric zeros
have even multiplicity exactly when this form is a nonzero
scalar times a square of a binary cubic. The same test covers arbitrary contact multiplicities,
not only distinct tangent contact points.
If the plane conic is a pair of distinct lines meeting at
\(P\), work in the quadratic extension if needed. On each line,
the cubic restriction has total degree three. For the
combined divisor to be even, away from \(P\) every
multiplicity on both lines must be even. Consequently \(P\)
must be a zero of odd multiplicity on each line.
The test is precisely that each restriction, in a parameter
with \(P\) as zero, vanishes to order one or three there
and that the residual homogeneous binary quadratic or
constant is a square up to scalar. This accounts for
scheme multiplicities because the plane divisor on the smooth
quadric is the sum of its two line divisors, and their
restrictions to the curve add at the meeting point.
No line is a component of the smooth irreducible curve.
For a cone, the double-line case was already excluded
as even. These criteria are exhaustive.

The odd theta characteristic counts over \(\F_3\) and \(\F_9\)
for the 16 curves are as follows.
\[
\begin{array}{r|rr@{\qquad}r|rr}
\toprule
i&\F_3&\F_9&i&\F_3&\F_9\\\midrule
1&0&0&9&4&36\\
2&2&2&10&2&12\\
3&0&2&11&2&6\\
4&2&10&12&0&2\\
5&2&2&13&0&2\\
6&2&12&14&0&12\\
7&4&6&15&0&6\\
8&2&4&16&12&24\\
\bottomrule
\end{array}
\]
Entry 9 additionally has 16 odd theta characteristics
over \(\F_{27}\), computed by the same test. The cone case
needs no quadratic extension for non-through-vertex smooth
conics.

\subsection{The symplectic rank test}
By Riemann--Mumford~\cite{mumford}, the theta characteristics
correspond Galois-equivariantly to the quadratic refinements of the
Weil form on \(J[2]\), with odd parity corresponding to Arf
invariant one. Write \(F\) for Frobenius on this eight-dimensional
symplectic \(\F_2\)-space, \(W=\ker(F-1)\), \(k=\dim W\).
To see that a fixed refinement exists, observe that the difference \(q\circ F-q\)
for any quadratic refinement \(q\) vanishes on \(W\),
so belongs to the image of the dual of \(F-1\), and a
linear shift makes it invariant. All fixed refinements
are then a torsor for \(W\), numbering \(2^k\). Their parity
imbalance is the absolute Gauss sum for the restriction
of a fixed refinement to \(W\), so is zero if nontrivial
on the radical, or \(2^{(k+\dim\operatorname{rad}W)/2}\)
otherwise. This follows from the usual nondegenerate
quadratic Gauss sum after quotienting by the radical.

The rational group order is 16, so \(k\le4\) and we require
\(k=4\). Entry 16 has twelve rational odd refinements,
forcing \(2^k\ge12\) and hence \(k=4\). It is a genuine
example. We exclude every other entry as follows.

\paragraph{Four-dimensional 1-primary space.}
The characteristic polynomials modulo two of \(P_{12}\),
\(P_{10}\), and \(E_3P_6E_0\) have the factor
\((X+1)^4\) exactly. The generalized 1-primary space
\(V_1\) is symplectic and orthogonal to its non-1 primary
complement (by the invariant pairing or B\'ezout decomposition).
If \(k=4\), \(F\) is the identity on \(V_1\), while
the complement has a unique fixed refinement since it has
no fixed vectors. A symplectic four-dimensional space
has six odd and ten even refinements. By additivity of Arf
invariant under orthogonal sums, the rational odd count
must therefore be six or ten. The observed counts exclude
every entry of these three types.

\paragraph{The unipotent type \(P_8 Z_8\).}
Here the characteristic polynomial modulo two is
\((X+1)^8\). For \(k=4\), the possible odd-refinement
counts from the preceding Gauss sum are
\(0,4,6,8,10,12,16\). In particular two is impossible.
This excludes entries 6, 8 and 10.
Entry 1 has zero rational odd refinements, which with \(k=4\)
forces the parity imbalance to be 16 and hence \(W\)
totally isotropic. Its dimension four implies \(W^\perp=W\).
Since \(F\) preserves the pairing, the image of \(F-1\)
is \(W^\perp\), so \((F-1)^2=0\) and \(F^2=1\).
All 120 geometric odd refinements would then be rational over
\(\F_9\), whereas the observed count is zero. Entry 1 is excluded.

\paragraph{Six-dimensional 1-primary space.}
The type \(E_3E_0S\) has characteristic polynomial
\((X+1)^6(X^2+X+1)\) modulo two. If \(k=4\), \(W\)
lies in a symplectic six-dimensional 1-primary space
and its radical has dimension at most two. Hence the
absolute parity imbalance is at most eight and the
rational odd count at least four. Entry 14 is excluded.

Entry 9 has four rational odd refinements and 36 odd refinements over \(\F_9\).
The latter gives a fixed-space dimension at least six for
\(F^2\). But the two-dimensional non-1-primary factor
has minimal polynomial \(X^2+X+1\), hence order three
and no fixed vectors for \(F^2\). It follows that \(F^2\)
is identity on the entire six-dimensional 1-primary
space, so \(k\ge3\). The complementary two-dimensional
space has a unique \(F\)-invariant refinement, necessarily
odd. Its element of order three permutes the three
nonzero vectors transitively, and its invariant quadratic
form therefore takes value one on all three. Thus the four
rational odd refinements count the four \emph{even}
invariant refinements on the six-dimensional primary
space, which has \(2^k\) invariant refinements in all.
Under \(F^3\) the complementary space becomes identity,
with three even and one odd refinements. On the primary
space \(F^3=F\) since \(F^2=1\).
The odd count over \(\F_{27}\) is therefore
\[
 3(2^k-4)+4=
 \begin{cases}16&k=3,\\40&k=4.\end{cases}
\]
The exact tritangent count is 16, so \(k=3\) and the
entry fails the exponent condition.

Only entry 16 survives. Its explicitly written cubic on
the cone is the equation in Theorem~\ref{four:main}. The above
smoothness and point-group tests establish both directions
of that theorem.

\section{Relative projectors, primary theta counts and plane sextics}\label{sec:obstructions}
\subsection{Eighteen candidate spectra}
Throughout Sections~\ref{sec:obstructions}--\ref{sec:sharp}, let $C/\F_3$ be a smooth
projective geometrically connected curve with $2J_C(\F_3)=0$. Write $g=g(C)$. By
Sections~\ref{sec:spectra}--\ref{sec:four}, it suffices to treat $5\le g\le9$, where $C$ is
nonhyperelliptic. Recall that $R(T)$ denotes the real Weil polynomial, so the Weil polynomial
is $X^gR(X+3/X)$. We use the following notation for the factors of $R$.
\[
\begin{array}{c|l@{\qquad}c|l}
\toprule E_2&T-2&E_3&T-3\\
 E_0&T&S&T^2-12\\
 P_4&T^2-2T-4&P_6&T^2-T-8\\
 P_8&T^2-4T+2&Z_8&T^2-8\\
 P_{10}&T^4-3T^3-11T^2+28T+16&&\\
 P_{12}&T^4-4T^3-7T^2+40T-32&&\\\bottomrule
\end{array}
\]
The refinements of Section~\ref{sec:four} leave 32 products in these genera. We exclude nine
by double covers, four by counting odd theta characteristics and one by imposing eight
prescribed line sections on a plane sextic.
\begin{theorem}\label{obstructions:main}
If $g\ge5$, then the real Weil polynomial of $C$ occurs in the following table.
\[
\begin{array}{cl}
\toprule g&\text{possible factorization}\\\midrule
5&E_2P_6^2,\ E_2P_4Z_8\\
6&P_8Z_8^2,\ E_2P_6E_0S,\ E_2P_4E_0S\\
7&P_4^2E_0S,\ P_8E_0SZ_8,\ E_3E_0^2SZ_8,\\
 &E_3P_6E_0^2S,\ E_2P_6E_0^2S,\ E_2P_4Z_8^2\\
8&P_8E_0^2SZ_8,\ E_3P_6E_0^3S,\ E_2P_4E_0SZ_8\\
9&P_4^2E_0SZ_8,\ E_3P_6E_0^2Z_8^2,\\
 &E_2P_6E_0^2SZ_8,\ E_2P_4E_0^2SZ_8\\\bottomrule
\end{array}
\]
\end{theorem}
We adapt the reduced-resultant method of Howe--Lauter~\cite{hl,hlnew} by constructing the same rational projector in two different integral endomorphism rings.

\subsection{Integral projectors and double covers}
Write $\pi$ for Frobenius and $\pi^\dagger$ for its Rosati adjoint. By Section~\ref{sec:criterion}, $\eta=2/(1-\pi)$ belongs to $\operatorname{End}_{\F_3}(J_C)$. Thus
\[
 t=\pi+\pi^\dagger,\qquad x=\eta\eta^\dagger=\frac4{4-t}
\]
are self-adjoint integral endomorphisms. The minimal polynomial of $t$ is the product of the
distinct irreducible real Weil factors. The minimal polynomial of $x$ on the factor $R_i$ is
the monic associate of $X^{\deg R_i}R_i(4-4/X)$. These transforms are integral and pairwise
coprime over $\Q$.

Partition the set of distinct factors into nonempty subsets $A,B$. Put $f_A=\prod_{i\in
A}R_i$, define $f_B$ similarly, and let $q_A,q_B$ be their monic transforms. For coprime monic
integral polynomials $f,g$, write $h_{f,g}$ for the inverse of $g$ modulo $f$ over $\Q$, of
degree less than $\deg f$. Let $d(f,g)$ be the least common denominator of its coefficients.
The projector
\[
 e_A=f_B(t)h_{f_A,f_B}(t)=q_B(x)h_{q_A,q_B}(x)
\]
acts as the identity on $A$ and as zero on $B$. Semisimplicity of Frobenius makes these
identities independent of the multiplicities. Both $d(f_A,f_B)e_A$ and $d(q_A,q_B)e_A$ are
integral. By B\'ezout's identity, so is $d_Ae_A$, where
\[
 d_A=\gcd\bigl(d(f_A,f_B),d(q_A,q_B)\bigr).
\]

\begin{lemma}\label{obstructions:double}
If $d_A\mid2$, then $C$ admits an involution over $\F_3$ whose quotient has real Weil polynomial given by one side of the partition, with the original multiplicities.
\end{lemma}
\begin{proof}
The self-adjoint integral endomorphism $u=2e_A-1$ satisfies $u^2=1$, so it preserves the
principal polarization. Both sides of the partition are nonempty, hence $u\ne\pm1$. By strong
Torelli~\cite[Chapter III, Theorem 12.1]{milne}, one of $u,-u$ is induced by an automorphism
$\sigma$ of $C$ over $\overline{\F}_3$. Since $C$ is nonhyperelliptic, the choice of sign is
unique. Faithfulness of the action on $J_C$ gives $\sigma^2=1$ and descent to $\F_3$. If
$p:C\to Y=C/\langle\sigma\rangle$ is the quotient map, then $p^*p_*=1+\sigma^*$ and
$p_*p^*=[2]$. Thus the image of $p^*$ is the invariant factor up to isogeny, as claimed.
\end{proof}

For a separable double cover $p:C\to Y$ in characteristic three, write $h=g(Y)$ and
$R=2g-4h+2\ge0$ for the total geometric ramification contribution. If $R=0$, then
$\#C(\F_{3^m})$ is even for all $m$. The kernel of $p^*$ on Jacobians is killed by two since
$p_*p^*=[2]$. A nontrivial geometric two-torsion line bundle in the kernel defines an
unramified double cover of $Y$ through which $p$ factors. Indeed its pullback is trivial, and
a scalar adjustment over the algebraic closure makes the trivialization compatible with
squaring. The factorization is between covers of degree two, so they coincide. Thus $p^*$ is
injective if $R>0$, and has kernel of order two if $R=0$, generated in the latter case by the
class defining the cover. In particular $2J_Y(\F_3)=0$ for a ramified cover. For an unramified
cover we have
\[
 2J_Y(\F_3)\subseteq\ker p^*,\qquad
 \#J_Y[2](\F_3)\ge\tfrac12\#J_Y(\F_3).
\]

For every $m\ge1$, with $N_m(V)=\#V(\F_{3^m})$, we also have
\[
 N_m(C)\le2N_m(Y),\qquad N_{2m}(C)+N_m(C)\ge2N_m(Y),\qquad N_{2m}(C)\ge2N_m(Y)-R.
\]
Each rational point of $Y$ over $\F_{3^m}$ has a split, inert or ramified fiber. Each fiber
contributes at least two to the sum in the middle inequality and at least two to $N_{2m}$
unless it is ramified. Summing gives the bounds.

For every partition with $d_A\mid2$, we test both quotient alternatives against
Riemann--Hurwitz, the inequalities above for $1\le m\le8$, parity for unramified covers and
the classifications of Sections~\ref{sec:low} and~\ref{sec:four} for ramified quotients of
genus at most four. The exact polynomial inversions and point counts in
\texttt{involutions.py} exclude the following nine spectra.
\[
\begin{array}{cl}
\toprule 5&E_2P_6Z_8\\
6&P_{12}Z_8,\ P_4^2Z_8,\ E_3P_6E_0Z_8\\
7&P_{12}E_0Z_8\\
8&P_4^2Z_8^2,\ E_3P_6E_0Z_8^2,\ E_2P_6^2E_0Z_8\\
9&P_{12}E_0Z_8^2\\\bottomrule
\end{array}
\]
For example, $E_2P_6Z_8$ has a projector of denominator dividing two onto $Z_8$ or its
complement. The genus-two quotient has four rational points, whereas $N_1(C)+N_2(C)=1+3<8$.
The genus-three quotient would be unramified and $N_1(C)=1$ is odd. Neither alternative is
possible.

\subsection{Odd refinements on the primary space}
Let $V=J_C[2](\overline{\F}_3)$ with its symplectic Weil pairing and Frobenius $F$. Its fixed
dimension is $k=\log_2\#J_C(\F_3)$. Let $V_1$ be its generalized $1$-eigenspace of dimension
$m$. Its orthogonal complement $V'$ is nondegenerate, $F$-stable and has no fixed vector
(primary decomposition and symplectic duality). In particular $m$ is even. A quadratic
refinement is a quadratic form with polar form the given alternating form. To see that a fixed
refinement exists, observe that for any refinement the difference $q(Fv)-q(v)$ is linear and
vanishes on $\ker(F-1)$, so is in the image of the dual of $F-1$ and can be cancelled by
adding a linear functional. There is a unique fixed refinement on $V'$. The invariant
refinements on $V_1$ form a torsor under $W=\ker(F-1)$, of dimension $k$.

For a fixed refinement $q$ on $V_1$, the Arf invariant changes by $q(w)$ upon adding $\langle
w,-\rangle$ for $w\in W$. Put $r=\dim\operatorname{rad}W$. The signed sum over $W$ vanishes if
$q$ is nonzero on its radical. Otherwise the sum is $2^r$ times a nondegenerate quadratic
Gauss sum of absolute value $2^{(k-r)/2}$. Since $r\le m-k$, the absolute imbalance is at most
$2^{m/2}$. The unique fixed refinement on $V'$ can change only its sign. By the correspondence
with theta characteristics~\cite{mumford}, the number of rational odd theta characteristics is
at least
\[
 2^{k-1}-2^{m/2-1}.
\]
If $m-k=1$, the restriction of $F-1$ to $V_1$ has rank one, so $F$ acts there by a
transvection $v\mapsto v+\langle v,c\rangle c$ with $c\ne0$. For an invariant refinement this
implies $q(c)=1$. Since $c$ lies in the radical of $W=c^\perp$ in $V_1$, the odd count is
exactly $2^{k-1}$.

Every rational odd theta characteristic gives an effective rational divisor of degree $g-1$
because an invariant line bundle descends over a finite field and an odd-dimensional section
space has a rational section. Distinct classes give distinct divisors. The number of effective
divisors is the coefficient of the zeta function. In the table below $A_{g-1}$ is that
coefficient and $L$ the lower bound just proved.
\[
\begin{array}{clrrrr}
\toprule g&\text{spectrum}&k&m&A_{g-1}&L\\\midrule
5&E_3E_0^2S&6&8&22&24\\
6&E_2P_6^2E_0&7&8&44&64\\
8&P_{12}E_0^2S&10&12&424&480\\
9&E_2P_6^2E_0^2S&11&14&938&960\\\bottomrule
\end{array}
\]
This removes four more spectra, leaving nineteen.

\subsection{Eight contact lines on a plane sextic}
Of the three remaining genus-five spectra we now exclude $E_2P_4S$, which gives
\[
 g=5,\quad N_1=N_2=0,\quad N_3=24.
\]
Thus there are eight distinct closed places $P$ of degree three. All divisors $2P$ are
linearly equivalent since $2J_C(\F_3)=0$. Distinct ones have disjoint supports, so the
complete linear system is basepoint-free, has degree six, and dimension $r\ge2$ (eight
distinct rational divisors exceed the four points of a projective line). The associated map is
separable because a ratio of two such sections has valuation two at a place, not divisible by
three. Let $\delta$ be its degree onto the normalization $Y$ of the image. A nondegenerate
image has degree at least $r$, so $\delta\in\{1,2,3\}$. If $\delta=2$, the image of degree
three has normalized genus at most one by Castelnuovo. Such a curve $Y$ has a rational point
over $\F_3$, whose fiber would give an $\F_9$-point of $C$, contradicting $N_2(C)=0$. If
$\delta=3$, the image is a conic with four rational points. For each divisor $2P$ the pullback
of the corresponding hyperplane divisor is supported solely at $P$, hence the image place $Q$
has degree one or three. Writing $e$ for its ramification index at $P$, finite flat degree
gives $\delta=e\deg(P)/\deg(Q)$. The multiplicities in $2P$ force $e\mid2$. Thus $e=1$ and
$\deg Q=1$, so the eight distinct $P$ would require eight distinct rational fibers of the
conic, a contradiction. Hence $\delta=1$, and Castelnuovo's bound for degree six in dimension
$r\ge3$ is at most four. The image is an integral plane sextic with normalization genus five,
total geometric delta invariant $10-5=5$, and eight distinct rational lines cutting out $2P$
on the normalization.

Let $f$ define the plane sextic. Its restriction to each chosen line $L$ is a binary sextic.
It is either a scalar times the square of an irreducible binary cubic (if $P$ maps to degree
three), or a scalar times a sixth power of a linear form (if $P$ maps to a rational point).
This follows from the equality of the intersection divisor with the pushforward of the
pullback Cartier divisor under normalization, including all contact multiplicities. In the
second case the rational image has at least three distinct geometric branches, since the
reduced normalization points over $P$ are three conjugate points. For a plane singularity the
delta invariant is the sum of the branch delta invariants and pairwise intersection
multiplicities, hence at least three. Distinct chosen lines cannot meet on the sextic because
a normalization point above an intersection would be in both disjoint divisors. Consequently
at most one of the eight lines is of the second type, and its unique rational zero cannot lie
on another chosen line. At every intersection of two chosen lines the nonzero restriction
values equal their respective scalar (every nonzero element of $\F_3$ squares to one). All
scalars coincide and normalize to one.

\paragraph{Certificate.} The thirteen rational lines are represented by dual vectors in
$\F_3^3$ normalized to first nonzero coordinate one. The action of elementary coordinate
shears and a sign change generates the projective linear group, and breadth-first enumeration
of the $\binom{13}{8}=1287$ subsets gives exactly three orbits. For each orbit representative,
assign to each line the square of a monic irreducible cubic, with eight choices per line. We
also allow a sixth power on at most one line, provided its zero lies off the other chosen
lines. On each line use an arbitrary fixed independent pair of rational spanning vectors.
These are exhaustive binary forms. Over $\F_3$ each irreducible cubic can be made monic, and
squaring removes its scalar. The restrictions are linear equations in the 28 sextic
coefficients. Incremental Gaussian elimination over $\F_3$ discards incompatible assignments.
Seven line restrictions determine at most one polynomial (a difference divisible by seven
distinct homogeneous linear factors has degree at least seven if nonzero). The complete
computation is in \texttt{sextic8.py}.
\[
\begin{array}{c|r}
\toprule\text{line-set orbit}&\text{compatible sextics}\\\midrule
1&1062\\2&1180\\3&2498\\\midrule\text{total}&4740\\\bottomrule
\end{array}
\]
A smooth $\F_3$- or $\F_9$-point on the plane curve would lift to the normalization, contrary
to $N_1=N_2=0$. There are therefore at most five $\F_9$-points, since each must be singular
and contributes at least one to the total delta invariant. Over any extension a rational
singular point with $b$ geometric branches has between zero and $b$ rational preimages. Its
contribution to the absolute point-count discrepancy is at most $\max(1,b-1)$, bounded by its
delta invariant. Summing over the rational singular points gives
\[
 |N_3(C)-\#(f=0)(\F_{27})|\le5.
\]
The exact point counts and gradient tests in \texttt{sextic8\_counts.py} give 3760 sextics
without a smooth $\F_3$ point. Imposing the $\F_9$ total-count and gradient conditions leaves
1382. The following table records their $\F_{27}$ point counts.
\[
\begin{array}{c|rrrrrr}
\toprule\text{count}&39&43&45&46&81&82\\\#\text{sextics}&48&144&600&126&432&32\\\bottomrule
\end{array}
\]
None lies in the interval $[19,29]$ required by $N_3(C)=24$. This excludes $E_2P_4S$,
including models with singular rational images of cubic places, and proves
Theorem~\ref{obstructions:main}.

\section{The Frobenius order and the genus-five spectrum}\label{sec:order}
\subsection{Eight spectra and a map to an elliptic curve}
The ring generated by Frobenius, Verschiebung and the two endomorphisms $\eta,\eta^\dagger$
yields additional integral projectors. These eliminate nine of the eighteen spectra of
Theorem~\ref{obstructions:main}. A separate analysis of double covers eliminates a tenth.
\begin{theorem}\label{order:main}
If $g\ge5$, the real Weil polynomial of $C$ occurs in the following table.
\[
\begin{array}{cl}
\toprule g&\text{necessary spectrum}\\\midrule
5&E_2P_6^2\\
6&P_8Z_8^2,\ E_2P_4E_0S\\
7&P_4^2E_0S,\ P_8E_0SZ_8,\ E_2P_4Z_8^2\\
8&E_3P_6E_0^3S\\
9&E_2P_4E_0^2SZ_8\\\bottomrule
\end{array}
\]
In genus five there is a separable morphism of degree three to the trace-two elliptic curve $E:y^2=x^3-x^2-1$.
\end{theorem}

\subsection{Computing the order and its projectors}
Let $f$ be the squarefree part of the characteristic polynomial of Frobenius $\pi$. By
semisimplicity, $\Q[\pi]\simeq\Q[X]/(f)$. For example, the real factor $S$ contributes
$(X^2-3)^2$ to the characteristic polynomial and only $X^2-3$ to $f$. Each idempotent acts on
an entire isotypic component.

Write $V=3/\pi=\pi^\dagger$ for Verschiebung. Since $\eta=2/(1-\pi)$ and $\eta^\dagger=2/(1-V)$ are integral, the order
\[
 \mathcal R=\Z[\pi,V,\eta,\eta^\dagger]\subset\operatorname{End}(J_C)\cap\Q[\pi]
\]
is available without knowing the full endomorphism ring. Begin with the power basis of
$\Z[\pi]$ and compute the multiplication matrices of the four generators by rational
polynomial reduction. Enlarge the current lattice by adding its images under all four
matrices. To obtain a basis of this sum, multiply all columns by a common positive
denominator, take the column Hermite normal form over $\Z$, and divide by that denominator.
This operation gives exactly the integer span of the columns. All elements remain integral
endomorphisms and hence lie in the product of the rings of integers of the field factors of
$\Q[\pi]$. This product contains $\Z[\pi]$ with finite index, so the increasing sequence
stabilizes. The final lattice contains one, is stable under the generators and lies in
$\mathcal R$, so it equals $\mathcal R$. The calculation checks stability by integral
transition matrices.

For a partition $A,B$ of the distinct irreducible Weil factors into two nonempty sets, let $f_A,f_B$ denote their respective products. The Chinese remainder theorem gives
\[
 e_A=f_B\,(f_B^{-1}\bmod f_A)\pmod f.
\]
The least common denominator of the coordinates of $e_A$ in this lattice basis is the least
$d>0$ with $de_A\in\mathcal R$. The corresponding denominator in
$\operatorname{End}(J_C)\cap\Q[\pi]$ divides $d$. Each component is Rosati-stable, so $e_A$ is
self-adjoint. If $d=1$, its image and complementary image split the principally polarized
Jacobian as a nontrivial polarized product, a contradiction. If $d=2$, the proof of
Lemma~\ref{obstructions:double} applies directly to $2e_A-1$. We test both possible quotients
using Riemann--Hurwitz, the three point-count inequalities of Section~\ref{sec:obstructions},
parity for unramified covers and the lower-genus classification for ramified covers. The
computation in \texttt{full\_order.py} excludes the following nine spectra.
\[
\begin{array}{cl}
\toprule 6&E_2P_6E_0S\\
7&E_3E_0^2SZ_8,\ E_3P_6E_0^2S,\ E_2P_6E_0^2S\\
8&P_8E_0^2SZ_8,\ E_2P_4E_0SZ_8\\
9&P_4^2E_0SZ_8,\ E_3P_6E_0^2Z_8^2,\ E_2P_6E_0^2SZ_8\\\bottomrule
\end{array}
\]
For $E_3P_6E_0^2Z_8^2$ the projector onto $Z_8^2$ has denominator one. Each of the other eight
spectra admits a partition of denominator two for which both quotient alternatives fail.

\paragraph{The elliptic projector.}
For the genus-five spectrum $E_2P_6^2$, the required integrality can be seen directly. Put
$v=4-t$ and $x=4/v=\eta\eta^\dagger$ as before. On the $E_2$ factor, $t=2$ and $v=x=2$. On the
$P_6$ component, $t^2-t-8=0$ gives $v^2-7v+4=0$, so $v+x=7$. Semisimplicity therefore gives
\[
 3e_{E_2}=7-v-x\in\mathcal R.
\]
The computation in \texttt{full\_order.py} also gives denominator three.

Let $i:E'\hookrightarrow J_C$ be the elliptic subvariety cut out by $e_{E_2}$ and let
$i^\dagger$ be its dual with respect to the principal polarizations. If the restricted
polarization line bundle has degree $\delta$, then $i^\dagger i=[\delta]$ and
$e_{E_2}=ii^\dagger/\delta$. The integral endomorphism $3e_{E_2}$ has image in $E'$, so write
it as $i b$ for $b:J_C\to E'$. Then $[\delta]b=[3]i^\dagger$. The kernel of $i^\dagger$ is an
abelian subvariety because $i^\dagger$ is dual to an inclusion. Its image under $b$ lies in
$E'[\delta]$ and is therefore trivial. Consequently $b$ factors through $i^\dagger$, giving
$3/\delta\in\operatorname{End}(E')\cap\Q=\Z$.

Choose a rational divisor class of degree one on $C$ (Lang's theorem for
$\operatorname{Pic}^1$ and the vanishing of the Brauer group of $\F_3$). Composing the
associated Abel--Jacobi map with $i^\dagger$ gives a nonconstant morphism $\varphi:C\to E'$
with $\varphi_*=i^\dagger$ and $\varphi^*=i$. Thus
$[\deg\varphi]=\varphi_*\varphi^*=[\delta]$. Since $\delta\mid3$ and $g(C)>1$, its degree is
three. An inseparable map of degree three over a perfect field would be purely inseparable and
factor through relative Frobenius with a degree-one residual map, forcing equal genera. Hence
$\varphi$ is separable. The trace of $E'$ is two, so $\#E'(\F_3)=2$. Theorem~\ref{low:th}
identifies $E'$ with the stated model.

\subsection{Quotients for the second genus-five spectrum}
The remaining genus-five spectrum to exclude is $E_2P_4Z_8$, with
\[
 \#J_C(\F_3)=64,\qquad (N_1,N_2,N_3,N_4,N_5)=(0,8,24,120,280).
\]
The calculation in $\mathcal R$ gives a denominator-two idempotent for $(E_2P_4)\mid Z_8$.
Hence $C$ is a double cover of either a genus-two $Z_8$ curve or a genus-three $E_2P_4$ curve.
In the first case $R=4$, the quotient has rational Jacobian group killed by two, and its
unique model from Section~\ref{sec:low} is $Y:y^2=x-x^5$ with $N_1(Y)=4,N_2(Y)=6$. None of its
four rational fibers can contain a rational point of $C$, so they are all inert and account
for all eight $\F_9$-points of $C$. In particular there is no rational or degree-two branch
place. The branch divisor must consist of a single place $D$ of degree four.

In the genus-three alternative $R=0$, so the cover is unramified. The quotient spectrum
$E_2P_4$ gives $\#J_Y(\F_3)=8$ and $(N_1,N_2,N_3)(Y)=(0,12,24)$. We cannot impose the exponent
condition on this quotient. The kernel bound of Section~\ref{sec:obstructions} only implies
that $\#J_Y[2](\F_3)\ge4$.

The plane-quartic enumeration in Section~\ref{sec:low}, before the bitangent test, gives just one curve with this triple, namely
\[
 Y_p:X^4+X^2Y^2-X^2YZ-X^2Z^2-Y^4+Y^3Z+Z^4=0.
\]
For hyperelliptic curves we repeat the binary octic enumeration of Section~\ref{sec:low},
retaining every squarefree form with the required counts regardless of two-rank. Of the 11664
squarefree forms, 42 satisfy the count conditions. The script
\texttt{anc/order/quotient\_check.py} gives the following three $\mathrm{GL}_2(\F_3)$-orbits.
Here $Y:y^2=f(x)$, the cycles are the lengths of Frobenius orbits on the branch points and
$k_Y=\dim_{\F_2}J_Y[2](\F_3)$.
\[
\begin{array}{clrrr}
\toprule Y& f(x)&\text{orbit size}&\text{cycles}&k_Y\\\midrule
Y_a&-1+x^3-x^4-x^5-x^6-x^8&24&(8)&1\\
Y_b&-1-x^4-x^6-x^8&12&(4,4)&2\\
Y_h&-1+x^2+x^3-x^7-x^8&6&(2,2,4)&3\\\bottomrule
\end{array}
\]
The kernel bound excludes $Y_a$. We must examine both $Y_b$ and $Y_h$, as well as the plane quartic $Y_p$.

\subsubsection{Ramified covers of the genus-two curve}
An odd-characteristic double cover with branch divisor $D$ has a square root line bundle of
$\mathcal O(D)$ on $Y$. Since $2J_Y(\F_3)=0$ and infinity is rational, $[D-4\infty]=0$. The
space $L(4\infty)$ has basis $1,x,x^2$, so $D$ must arise from an irreducible quadratic in $x$
whose pullback is an inert degree-four place. Over $\F_3$ the possibilities are $x^2+x-1$ and
$x^2-x-1$ because the third irreducible quadratic $x^2+1$ is a branch factor of $Y$. This is
also checked over $\F_9$. All other Kummer classes with this branch divisor differ by an
unramified class, and these are products of the functions $x,x-1,x+1$ and a nonsquare
constant. Indeed the four rational two-torsion classes represented by $x,x-1,x+1,x^2+1$
satisfy just the relation that their sum is zero, giving the three-dimensional rational
two-torsion of the Jacobian (the standard even-branch-subset description). A square class with
even divisor maps to a two-torsion line bundle, with kernel the constants modulo squares. Thus
we have exactly $2\cdot8\cdot2=32$ cover presentations.

For each cover the quadratic fiber count at a point over $\F_{3^m}$ is one if the valuation is
odd, and otherwise one plus the character of the leading unit after removing an even power of
a uniformizer. At finite branch roots of the base hyperelliptic equation $y^2=g(x)$, the
normalized value of a factor $p(x)$ vanishing there is $p'(a)/g'(a)$ using $y$ as parameter.
Infinity uses $x^2/y$ as uniformizer and $x(x^2/y)^2\to-1$. The exact count through $\F_{243}$
(\texttt{branched5.py}) leaves the following two presentations.
\[
\begin{aligned}
C_1:&\quad y^2=x-x^5,\quad z^2=-(x^2+x-1)(x-1)(x+1),\\
C_2:&\quad y^2=x-x^5,\quad z^2=x(x^2-x-1).
\end{aligned}
\]
Both presentations have the required point counts. We apply the theta characteristic test below.

\subsubsection{Unramified covers of the hyperelliptic genus-three curves}
\paragraph{The curve $Y_h$.}
Its branch polynomial factors as
\[
 f(x)=-(x^2+1)(x^2+x-1)(x^4-x-1).
\]
The branch orbits have lengths $2,2,4$, and the rational Jacobian two-torsion has dimension
three. Two independent classes come from $x^2+1$ and $x^2+x-1$. The third is the
alternating-subset class, whose representative chooses every other branch point on each
Frobenius cycle. To make it explicit, choose $A\in\F_9[x]$ such that $A\bar A=f$, where bar is
coefficient Frobenius. The two factors are disjoint and exchanged by Frobenius. The exact
script constructs $A$ and checks its product. Over $\F_9=\F_3[u]/(u^2+1)$ it uses coefficient
encodings $a+3b$ for $a+bu$, giving the five coefficients $(4,5,3,1,4)$ in increasing order.
The Kummer function
\[
 A+\bar A+2y\in\F_3(Y_h)
\]
represents this class, since over $\F_9$ it differs from $A$ by the square $(1+y/A)^2$. The
three functions have even divisors. The three classes are independent by the branch-subset
description, and every twist is among their products times a constant. Where the function
vanishes, the identity $(A+\bar A+2y)(A+\bar A-2y)=(A-\bar A)^2$ permits evaluation of the
other factor with the nonsquare constant correction (the square of an anti-invariant element
of $\F_9$ is twice an $\F_3$-square). This deals also with infinity after removing the pole of
degree four. The 14 nonconstant-class covers have $N_2$ equal to $4,16$ or $24$, never eight,
by \texttt{unram\_hyper5.py}. The remaining constant classes give a disconnected cover or a
constant field extension. This excludes $Y_h$.

\paragraph{The curve $Y_b$.}
Write $f_b=-1-x^4-x^6-x^8$ and let $u^2=-1$ in $\F_9$. We represent the three nonzero rational two-torsion classes by the following quartics.
\[
\begin{aligned}
 P&=x^4-x^3+x^2+x-1,\\
 A&=(1+u)x^4+(2+u)x^3+2+2u,\\
 B&=(1+u)x^4+(2+2u)x^2+2+u.
\end{aligned}
\]
Indeed $f_b=-P(x)P(-x)=A\bar A=B\bar B$, where the bar denotes coefficient Frobenius. Each
quartic selects a four-element branch subset invariant up to complement. The three subsets are
distinct even modulo complementation, as seen by comparing the factors up to scalar. Since
$k_{Y_b}=2$, they exhaust the nonzero classes.

For $P$ take the square class of $P$ itself. For $H=A$ or $B$ take that of $H+\bar H+2y$,
which equals $H(1+y/H)^2$ over $\F_9$. In each case multiply by $c\in\{1,2\}$ to include both
constant twists. Over $\F_9$ the cover is the smooth model of
\[
 z^2=cH,\qquad w^2=cG,\qquad y=zw/c,\qquad
 G=\begin{cases}-P(-x)&H=P,\\ \bar H&H=A,B.\end{cases}
\]
For $H=A,B$, descent exchanges $z$ and $w$, so $(z+w)^2=c(H+\bar H+2y)$ gives the specified
rational cover. The inverse change of variables is $z-w=c(H-\bar H)/(z+w)$. Both twists have
the same counts over even extensions. The two quartics have disjoint simple roots. At finite
$x$ one counts the roots of the two quadratic equations independently, and at infinity one
uses the leading coefficients for $z/x^2,w/x^2$. The calculation in
\texttt{quotient\_check.py} yields
\[
 \begin{array}{c|rrr}\toprule H&P&A&B\\\midrule
 N_2&16&0&8\\
 N_4&120&56&120\\\bottomrule
 \end{array}
\]
Only $H=B$ survives. We test both of its twists below.

\subsubsection{Unramified covers of the plane quartic}
In homogeneous coordinate order $(X,Y,Z)$, the six rational bitangents to $Y_p$ have the following normalized coefficient vectors.
\[
 (0,1,2),\ (1,2,1),\ (1,1,2),\ (0,1,0),\ (1,1,0),\ (1,2,0).
\]
They are obtained by restricting the quartic to all 13 rational lines and testing whether the
binary quartic is a scalar times a square. Their tangency halves are six distinct elements in
the affine torsor of eight rational theta classes. Differences of pairs exhaust every nonzero
rational two-torsion class, since any two translates of a subset of size six in a group of
size eight meet. Thus the thirty presentations
\[
 Z_0^2=c L_iL_j,\quad i<j,\quad c\in\{1,2\}
\]
on the pullback of the hyperplane line bundle cover every geometrically connected unramified
double cover (equivalently use the square class $cL_i/L_j$). Some are duplicate covers, a
harmless superset. For point counts evaluate the line product's square class using the leading
local terms of each bitangent. At a contact point solve the quartic's local implicit equation
in the coordinate with nonzero derivative, retaining the first nonzero line coefficient. All
line contacts are even by construction. The exact script \texttt{unram\_plane5.py} finds seven
pairs matching the first four point counts for both twists. With the displayed lines indexed
from zero, these pairs are
\[
 (0,3),(1,2),(1,4),(1,5),(2,4),(2,5),(4,5)
\]
and we test these fourteen presentations by counting theta characteristics.

\subsection{Exact parity obstruction on the surviving quadratic covers}
If one of the surviving presentations has the required group, it has genus five and fixed
dimension $k=6$ on geometric two-torsion. The Gauss sum bound in
Section~\ref{sec:obstructions} gives at least $2^{6-1}-2^{5-1}=16$ rational odd theta
characteristics.

Every rational odd theta characteristic has a rational effective representative. Thus even the
total number of rational effective theta classes must be at least sixteen. A class with
$h^0=r$ has $(3^r-1)/2$ rational effective divisors, so classes represented by one and four
divisors have odd and even parity, respectively.

All rational effective divisors of degree four on any candidate with $N_1=0$ have support of
degrees two and four only, and therefore their entire geometric support lies over $\F_{81}$.
We examine the 121 projective rational canonical sections, recording each zero divisor as a
vector of valuations at the $\F_{81}$-points of the cover. If the sum is eight, the full
canonical divisor is accounted for. Among these sections the contact sections are exactly
those whose valuations are all even. The resulting halves are all rational effective theta
divisors. Two distinct halves $D,D'$ represent the same theta characteristic if and only if
$D+D'$ is a canonical divisor, since $2D\sim K_C$ makes this equivalent to $D\sim D'$. Thus
comparing the exact vectors for the 121 sections gives the classes without any ambiguity about
multiple contacts. The calculation requires only effective classes.

\subsubsection[The unramified twists over the rank-two quotient]{The two unramified twists over $Y_b$}
For $H=B$, with $u^2=-1$ as in the factorization of $f_b$, the five differentials
\[
 (1,x,x^2,z+w,u(z-w))\,\frac{dx}{y}
\]
form a rational canonical basis. Indeed $dx/y$ is pulled back from the base, with zeros of
order two at the points over infinity and no other zeros. The displayed functions have poles
of order at most two there and no other poles. They are invariant under the descent exchanging
$z,w$ and sending $u$ to $-u$. Linear independence follows from the independence of $1,z,w$
over $\F_9(x)$ in the biquadratic extension.

Over a finite value $x=a$ away from the branch locus of the map to the $x$-line, use $x=a+t$
and expand both square roots. At a root of one radicand $D=cB$ or $c\bar B$, put
$x=a+t^2/D'(a)$. The ramified root is $t$ times a unit with leading coefficient one after
choosing the sign of $t$, and the other root has nonzero constant term. At infinity set
$t=1/x$ and scale the five functions by $t^2$. With this choice of trivialization the
remaining differential factor is a unit in each chart. The script \texttt{quotient\_check.py}
uses series modulo $t^{12}$, sufficient for all orders through eight even after removing $t^2$
from a radicand. For each twist it finds 120 points over $\F_{81}$ and 43 projective canonical
sections with entire divisor supported there. The 20 contact sections yield three classes of
size four and eight singleton classes. Thus there are only eight rational odd theta
characteristics, excluding both twists.

\subsubsection{Canonical sections of the ramified biquadratic models}
Each ramified candidate is a smooth normalization of a biquadratic cover of the $x$-line,
$y^2=g(x)$, $z^2=h(x)$. Here $g=x-x^5$ and $h$ is one of the two polynomials in the two models
$C_1,C_2$ above. Let $\ell$ be the common squarefree factor of the two polynomials, namely
$x^2-1$ or $x$, and put $w=yz/\ell$. The three quotient genera are two, one, two. Pullbacks of
their usual hyperelliptic differential bases are independent (in the three distinct nontrivial
eigenspaces for the Klein group of order four, prime to the characteristic). Their dimensions
sum to five. A canonical basis on the normalization is consequently
\[
 (z,xz,y,\ell,x\ell)\,\frac{dx}{yz}.
\]
All local point and section evaluations use power series over the explicit field
$\F_{81}=\F_3[v]/(v^4+v+2)$ to precision sixteen. At a finite unramified point use $x=a+t$
with the two nonzero square roots for $y,z$ as appropriate. At a ramified point put $x=a+st^2$
with $s$ the inverse derivative of a vanishing square root's defining polynomial. This makes
its leading quadratic coefficient one. The other root, if also vanishing, is available
precisely when the derivative ratio is a square in the residue field. The two branches above a
common branch factor are distinguished by the two signs of that ratio's square root. A square
root of a series with nonzero leading term is computed recursively by dividing at each
coefficient by twice its nonzero leading root. A vanishing square root starts with $t$ times
such a unit. The order of the differential prefactor $dx/(yz)$ is
$1-\mathbf1_{g(a)=0}-\mathbf1_{h(a)=0}$ at ramified points and zero at unramified points. At
infinity put $x=s/t^2$ with $s=g_5^{-1}$ (the inverse leading coefficient of $g$), and expand
$t^5y$ and $t^{\deg h}z$, which are units. The differential prefactor has order $-3+5+\deg h$.
Multiply the five coefficient expressions by a common sufficiently high power of $t$ and
offset that order. The two points over infinity are distinguished by the signs of the second
leading root. All these substitutions are local parameters after the stated choices because
every quadratic ramification is tame and simple. The truncation is more than sufficient to
recover any section order at most eight, even after dividing out its leading pole or
square-root power.

The script \texttt{branched5\_theta.py} enumerates 120 points over $\F_{81}$ on each model.
For each there are 45 canonical sections whose full divisor lies in that field. Exactly eight
are contact sections. Their halves form two classes of size four each, so there are zero
rational odd theta classes. This contradicts the necessary sixteen, eliminating the ramified
alternative.

\subsubsection{Canonical sections of the unramified plane-quartic covers}
For each of the fourteen plane-quartic presentations, put $Z_0^2=cL_iL_j$, interpreted as a
section of the pullback hyperplane bundle. Because the cover is unramified, its canonical
bundle is the pullback of the canonical bundle of the quartic, namely $\mathcal O(1)$. Both
bitangent contact halves consist of degree-two places, so they have four distinct simple
geometric points in their union (distinct tangent lines cannot share a tangency point). Find a
conic $Q$ through these four points independent of $L_iL_j$. Such conics form a space of
dimension at least two since the four points impose at most four conditions on the six conic
coefficients. The two sections $Z_0$ and $Q/Z_0$ are regular because the zeros of $Z_0$ are
precisely the two contact halves pulled back, and $Q$ vanishes there. Both are anti-invariant
under the deck involution. They are independent because $Q$ is not proportional to $L_iL_j$.
Together with the three pullback coordinate sections they give a basis of the five-dimensional
canonical space, as the former two are anti-invariant and the latter three are invariant. The
algorithm selects $Q$ by finite enumeration and certifies independence by the nonconstant
sampled ratio $Q/(L_iL_j)$.

For each point of the base quartic over $\F_{81}$, normalize a nonzero projective coordinate
to one. Since the base is smooth, some other coordinate has nonzero partial derivative of its
equation (Euler's relation ensures a nonzero derivative outside the fixed coordinate). Expand
the remaining free coordinate by adding $t$, solve recursively for the dependent coordinate,
and evaluate the bitangent product and conic. The product has order zero or two. Divide out
that power of $t$ before taking its square root and enumerate both residue roots when
available. For $Q/Z_0$, divide both numerator and denominator by the appropriate power of $t$
and use unit-series division. The resulting five local section coefficients are in the chosen
ordinary affine trivialization of $\mathcal O(1)$. The script \texttt{unram\_plane5\_theta.py}
uses precision fourteen, checks the degree bound on every computed section and obtains exactly
120 points of the cover in each case. Both twists give the same entries in the table.
\[
\begin{array}{c|rrrr}
\toprule \text{pairs}&\text{full sections}&\text{contact sections}&\text{even classes}&\text{odd classes}\\\midrule
(0,3),(1,2),(4,5)&49&20&4&4\\
(1,4),(1,5),(2,4),(2,5)&45&12&2&4\\\bottomrule
\end{array}
\]
The effective even classes each have four halves, and the odd classes one. Thus every
presentation has only four rational odd theta characteristics, again fewer than sixteen. This
eliminates the unramified plane-quartic alternative, finishing the proof of
Theorem~\ref{order:main}.

\section{Ramified quotients and the genus-seven bound}\label{sec:ramified}
\subsection{Branch divisors and twists}
We now use the ramification of four double covers forced by the projectors of Section~\ref{sec:order}. In each case the branch divisor lies in a single explicit linear system.
\begin{theorem}\label{ramified:main}
One has $g(C)\le7$. For $g(C)\ge5$ the possible real Weil polynomials are listed below.
\[
\begin{array}{cl}
\toprule 5&E_2P_6^2\\
6&P_8Z_8^2\\
7&P_4^2E_0S,\ P_8E_0SZ_8\\\bottomrule
\end{array}
\]
\end{theorem}

In each of the four cases, Riemann--Hurwitz or the inequality $N_{2m}(C)+N_m(C)\ge2N_m(Y)$
excludes the larger quotient. The remaining quotient map $C\to Y$ is ramified, so pullback on
Jacobians is injective and $2J_Y(\F_3)=0$. The branch divisor on $Y$ is reduced, of degree
$R=2g(C)-4g(Y)+2$. The eigenspace decomposition of the finite flat algebra of the cover gives
$\mathcal O_Y\oplus L^{-1}$, with multiplication defined by a section of $L^2$ cutting out the
branch divisor. Since $2J_Y(\F_3)=0$, the divisor is linearly equivalent to $2D_0$ for any
rational divisor $D_0$ of degree $R/2$. In particular, when $P\in Y(\F_3)$, we can take
$2D_0=RP$.

For a fixed reduced branch divisor represented by $\operatorname{div}(f)+2D_0$, all quadratic
function-field extensions with that divisor are $z^2=fu$, where the square class $u$ is
unramified, meaning that all its valuations are even. Such classes are an extension of
$J_Y[2](\F_3)$ by $\F_3^*/\F_3^{*2}$, as follows by mapping an even divisor of a function to
its half-divisor class. We explicitly give enough generators for each base curve below. At
every point over $\F_{3^m}$ the number of rational points upstairs is one at an odd valuation
of the radicand. Otherwise it is one plus the quadratic character of the leading local unit
after removing an even power of a local parameter. In particular a monic polynomial square
class can be evaluated by exact field arithmetic, using local units at a zero or pole of even
order.

\subsection[Genus-six ramified quotient]{Genus six with spectrum $E_2P_4E_0S$}
The quotient spectrum must be $P_4$ (the other factor has genus four, too large by
Riemann--Hurwitz). Sending a rational branch point to infinity in the unique genus-two model
of Section~\ref{sec:low} with this spectrum gives
\[
 Y:y^2=x^5-x^3-x^2+x-1.
\]
The point data are
\[
 (N_1,N_2)(Y)=(2,10),\qquad (N_1,\ldots,N_5)(C)=(0,6,24,38,280).
\]
Both rational fibers must be inert, accounting for four points over $\F_9$. Exactly two
further $\F_9$-points must lie over degree-two base places. Since an unramified split
degree-two fiber contributes four, a ramified one contributes two, and an inert one
contributes zero, one degree-two place ramifies and all other degree-two places are inert.
Riemann--Hurwitz gives total branch degree six. No rational branch is possible, so the
remaining branch consists of one degree-four place. The branch divisor lies in $|6\infty|$ and
avoids infinity. Its function is a normalized monic cubic plus a scalar $y$ (basis
$1,x,x^2,x^3,y$). There are $3^4=81$ such expressions. We retain only those with a simple
degree-two and a simple degree-four zero orbit. In the code, for $f=A(x)+by$ at $y\ne0$, the
derivative relative to $x$ is $A'(x)+b g'(x)/(2y)$, where $g$ is the defining quintic. At
$y=0$ the parameter $y$ gives derivative $b$. Testing zero counts over the first four
extensions and these derivatives leaves ten admissible branch divisors.

The branch polynomial of the hyperelliptic quotient factors as $(x+1)(x^2+1)(x^2-x-1)$. The
square classes of $x+1$ and $x^2+1$ generate its rational two-torsion via branch-divisor
halves, and together with both constants we have eight twists per branch divisor. For a
vanishing branch factor $p(x)$, remove $y^2$ and use the leading unit $p'(a)/g'(a)$. At
infinity the leading unit of $x$ after removing a double pole is one, since the quintic is
monic. The exact enumeration of all 80 presentations (\texttt{ramified6.py}) leaves none
matching the required five counts. This excludes the spectrum.

\subsection[Genus-seven ramified quotient]{Genus seven with spectrum $E_2P_4Z_8^2$}
The denominator-two projector isolates $E_2P_4$ or $Z_8^2$. The latter quotient has genus four
and four rational points, while $N_1(C)+N_2(C)=0+4<8$, so only the genus-three quotient is
possible. Here $R=4$, hence it is ramified and the two possible quotients are the following
curves from Section~\ref{sec:low}.
\[
\begin{aligned}
 Y_h&:y^2=-1+x^2+x^3-x^7-x^8,\\
 Y_p&:X^4+X^2Y^2-X^2YZ-X^2Z^2-Y^4+Y^3Z+Z^4=0.
\end{aligned}
\]
Both have rational Jacobian of order eight and exponent two. The first has the rational
hyperelliptic pencil class (a theta characteristic). The second has rational bitangents.
Consequently every branch divisor is linearly equivalent to the canonical divisor. The target
counts are $(0,4,24,148,280)$.

On $Y_h$, the canonical linear system comes from binary quadratics in the hyperelliptic
coordinate. A reduced branch divisor requires distinct roots and avoids the branch locus of
the hyperelliptic map. Including a possible single root at infinity, the seven possible monic
polynomials in the affine coordinate are
\[
 x,\ x+1,\ x-1,\ x^2+x,\ x^2-x,\ x^2-1,\ x^2-x-1.
\]
The generators used for $Y_h$ in Section~\ref{sec:order} are the branch factors
$x^2+1,x^2+x-1$, and the alternating branch-subset class represented by $A+\bar A+2y$, where
$A\bar A$ is the hyperelliptic branch polynomial and $A$ is the explicitly constructed
degree-four factor over $\F_9$. The formula $(A+\bar A+2y)(A+\bar A-2y)=(A-\bar A)^2$ allows
leading-unit evaluation where the first factor vanishes. The anti-invariant square contributes
the nonsquare constant two. As before there are eight Jacobian twists and two constants. At
infinity a degree-one polynomial has odd pole, so is branched. A monic degree-two polynomial
has even pole and leading unit one in the coordinate $1/x$. The exact enumeration of 112
presentations (\texttt{ramified7\_hyper.py}) finds no match.

On the plane quartic $Y_p$, rational canonical divisors are cut out by rational lines. There
are no rational points, so a nontransverse rational line must be tangent at a point of degree
two and at its conjugate, hence is a bitangent. The six rational bitangent lines were
enumerated in Section~\ref{sec:order}, so the other seven lines are transverse and give the
possible reduced branch divisors. Fix one bitangent $L_0$. The radicand $L/L_0$ represents the
branch divisor up to an even divisor. The trivial class and ratios of bitangent pairs exhaust
all rational unramified classes (six rational theta classes among eight, so their pairwise
differences exhaust the underlying group). Including both constants and retaining repetitions
gives $7\cdot(1+15)\cdot2=224$ presentations. At a bitangent contact, implicit power-series
expansion of the smooth plane quartic gives the normalized even-order leading coefficient of
the line. The radicand for each extension has odd valuation exactly at a point of $L$.
Otherwise use those leading quadratic characters. The exact count
(\texttt{ramified7\_plane.py}) over the first five extensions again finds no match. Both
quotient alternatives are impossible.

\subsection[Genus-eight ramified quotient]{Genus eight with spectrum $E_3P_6E_0^3S$}
The idempotent forces the genus-two $P_6$ quotient, the other genus-six alternative being impossible by Riemann--Hurwitz. The base is the unique genus-two $P_6$ model
\[
 \begin{gathered}
 Y:y^2=x+x^3+x^4-x^5,\\
 (N_1,N_2,N_3,N_4)(Y)=(3,5,12,89),\quad
 (N_1,N_2,N_3,N_4)(C)=(0,8,12,8).
 \end{gathered}
\]
All three rational fibers are inert, giving six points over $\F_9$. The unique degree-two base
place must ramify to give the remaining two. These already account for all eight points over
$\F_{81}$, so no degree-four base place splits or ramifies. The branch degree is ten. For the
three degree-three base places, let $s_3,r_3$ denote their split and ramified counts. Then
$2s_3+r_3=4$ from $N_3(C)=12$ and inert rational fibers. Either $s_3=2,r_3=0$ or
$s_3=1,r_3=2$. The latter consumes six of the eight remaining ramification degrees, leaving
two that cannot be filled (the unique degree-two place has already ramified and rational
branching is impossible). Hence $r_3=0$. The remaining branch is one degree-eight place (all
available other branch degrees are at least five and two such degrees already exceed eight).

The branch divisor thus belongs to $|10\infty|$ and avoids infinity. A function representing it is
\[
 f=x^5+A_4(x)+y B_2(x),\qquad \deg A_4\le4,\quad\deg B_2\le2,
\]
using the pole orders two and five for $x,y$ at infinity. There are $3^8$ normalized
coefficient vectors. The base branch polynomial factors as $-x(x+1)(x^3+x^2+x-1)$, and $x,x+1$
generate the rational Jacobian two-torsion. We include eight unramified twists. At infinity
$x$ has normalized leading unit $-1$. At a zero of a base branch factor use the same
derivative quotient as above. The primary section $f$ must have respectively $0,2,0,2$
distinct zeros on the affine base over $\F_3,\F_9,\F_{27},\F_{81}$, and each must contribute
one (simple branch). For the exclusion it is harmless to allow additional candidates with
repeated unknown high-degree zeros, treating the allowed low-degree zeros as simple. Every
genuine branch divisor is contained in this tested superset. Exact vectorized finite-field
arithmetic (\texttt{ramified8.py}) gives
\[
\begin{array}{c|rrrr}\toprule\text{extension degree}&1&2&3&4\\\text{remaining presentations}&2916&324&114&0\\\bottomrule\end{array}
\]
a contradiction.

\subsection[Genus-nine ramified quotient]{Genus nine with spectrum $E_2P_4E_0^2SZ_8$}
The idempotent gives the genus-two $Z_8$ quotient $Y:y^2=x-x^5$. The genus-seven alternative violates Riemann--Hurwitz. Here
\[
 (N_1,N_2,N_3,N_4)(Y)=(4,6,28,110),\qquad (N_1,N_2,N_3,N_4)(C)=(0,8,24,48).
\]
The four inert rational fibers contribute eight points over $\F_9$, so the unique degree-two
base place is also inert. Together these fibers account for twelve points over $\F_{81}$. The
total branch degree is twelve. There are eight degree-three and twenty-six degree-four base
places. Counting split and ramified fibers gives $2s_3+r_3=8$ and $2s_4+r_4=9$. Thus $r_3$ is
even and $r_4$ is positive and odd. If $r_3\ge2$, then $3r_3+4r_4\ge10$. No branch place of
degree one or two is available, so equality $3r_3+4r_4=12$ would be necessary. Reducing modulo
three forces $r_4\ge3$, which leaves no room for $r_3>0$. Hence $r_3=0$. Either $r_4=3$, using
the entire degree, or $r_4=1$, leaving degree eight. In the latter case all further branch
places have degree at least five, so the remaining degree must come from one degree-eight
place.

The branch divisor belongs to $|12\infty|$ and avoids infinity. The normalized section is
\[
 f=x^6+A_5(x)+yB_3(x),\qquad \deg A_5\le5,\quad \deg B_3\le3.
\]
For each of the $3^{10}$ coefficient vectors we test sixteen twists, given by products of
$x,x-1,x+1$ and both constants. As above the required number of affine section zeros over the
first three extensions is zero. Over $\F_{81}$ it is four or twelve, all simple. For the
necessary finite sieve we again allow a superset and count each such zero as a branch point.
The exact script \texttt{ramified9.py} gives
\[
\begin{array}{c|rrrr}\toprule\text{extension degree}&1&2&3&4\\\text{remaining presentations}&17496&7776&1758&0\\\bottomrule\end{array}
\]
so there is no such curve. This completes Theorem~\ref{ramified:main}.

The two larger enumerations use integer matrix products on base-three digits. Entries are at
most two and the inner dimension is at most eleven, so the sums are at most $44$ and fit in
signed 16-bit integers before reduction modulo three.

\section{Unramified quotients and the genus-six bound}\label{sec:unramified}
\subsection{The remaining genus-seven spectra}
The two genus-seven spectra in Theorem~\ref{ramified:main} force unramified double covers. In this case the two-rank of the quotient is the decisive constraint.
\begin{theorem}\label{unramified:main}
One has $g(C)\le6$. The only possible real Weil polynomials in genera five and six are $E_2P_6^2$ and $P_8Z_8^2$, respectively.
\end{theorem}

\subsection{Forced unramified quotients}
The projector calculation of Section~\ref{sec:order} shows that a curve with spectrum
$P_4^2E_0S$ must have an involution giving quotient spectrum either $P_4^2$ (genus four) or
$E_0S$ (genus three). The spectrum $P_8E_0SZ_8$ gives either $P_8Z_8$ (genus four) or $E_0S$
(genus three). For the genus-three candidate $E_0S$ one has four rational points, while the
target genus-seven curves have $(N_1(C),N_2(C))=(0,4)$ or $(0,0)$ respectively. This
contradicts the universal double-cover bound $N_1(C)+N_2(C)\ge 2N_1(Y)$, obtained by counting
each rational base fiber. Thus the quotient has genus four, and the degree-two cover is
unramified by Riemann--Hurwitz.

Both proposed quotient spectra give $\#J_Y(\F_3)=16$. By the kernel calculation of
Section~\ref{sec:obstructions}, we must have $\#J_Y[2](\F_3)\ge8$. We show that every
genus-four quotient candidate has rational two-rank at most two.

\subsection{Exhaustion of genus-four quotient models}
The two possible quotient point-count tuples over the first four extensions are
\[
 P_4^2:(0,10,0,74),\qquad P_8Z_8:(0,6,24,82).
\]
A hyperelliptic genus-four curve has a binary decic presentation. Since there is no rational
point, infinity is not a branch point and the leading coefficient of the affine decic is two.
Its value at each of the three rational affine coordinates is two as well. We enumerate every
such degree-ten polynomial, test squarefreeness by the gcd with its derivative, count the
points over the four explicitly constructed fields and identify binary decics related by
$\mathrm{GL}_2(\F_3)$ substitutions. The exact program \texttt{hyperquotients.py} checks 2058
squarefree forms and finds exactly one isomorphism class with one of these spectra. It has the
$P_4^2$ spectrum and equation
\[
 y^2=-1+x^2+x^4+x^6+x^8-x^{10}.
\]
Its geometric branch points have Frobenius orbit lengths $2,4,4$ (the program checks this by
polynomial gcds with $X^{3^i}-X$). The geometric Jacobian two-torsion is the even subsets of
ten branch points modulo the full set. Since all cycles are even, the space of fixed unions
modulo the full set has dimension $3-1=2$. A subset sent to its complement would have size
five, odd, and hence does not contribute. Thus its rational rank is two, too small.

A nonhyperelliptic smooth genus-four curve has canonical model a complete intersection of a unique quadric and a cubic in $\mathbb P^3$. The quadric is one of
\[
 xy-zw,\qquad xy-z^2-w^2,\qquad xy-z^2
\]
up to projective equivalence. A lower-rank quadric cannot contain the required smooth integral
canonical curve. For each form the cubic is considered modulo the quadric times a linear form,
giving a basis of sixteen degree-three monomials not divisible by $xy$. The projective
orthogonal similitudes act on these coefficient classes. Our previous genus-four enumeration
used the same explicit reflection/similitude generators, or quotient reflections and radical
shears on the cone, whose linear group closure orders are 2304, 2880, 2592 respectively. The
signed evaluations of a normalized cubic on the rational quadric points form an orbit problem
under these generators. There can be no zero evaluation here. Allowing at most one as in the
previous search is a harmless superset, which is filtered by exact $N_1=0$. The reduced
evaluation linear systems have ranks 16, 10, 12 respectively. We enumerate all compatible
coefficient preimages. The exact counts on the quadrics over the next three extensions and the
projective Jacobian-minor smoothness test (Gr\"obner unit ideal on each of the four affine
charts) give the counts in the following table (\texttt{quotients.py}).
\[
\begin{array}{c|rr}
\toprule \text{quadric}&P_4^2&P_8Z_8\\\midrule
\text{split}&0&0\\\text{nonsplit}&0&2\\\text{cone}&0&2\\\bottomrule
\end{array}
\]
Thus the first genus-seven spectrum is already excluded. For the second, the four cubic coefficient vectors (in order $x^iy^jz^kw^{3-i-j-k}$, increasing $i,j,k$, with $ij=0$) are
\[
\begin{array}{c|l}
\toprule \text{quadric}&\text{coefficient string}\\\midrule
\text{nonsplit}&0000011001202001\\
\text{nonsplit}&0001110202212102\\
\text{cone}&1000000211201222\\
\text{cone}&1000100012112112\\\bottomrule
\end{array}
\]
They need not have elementary rational Jacobian group, so an independent rank test is essential.

\subsection{Exhausting rational two-torsion by a degree-eight linear system}
Let $Y$ be one of these four curves, with $N_1(Y)=0,N_2(Y)=6,N_4(Y)=82$. Choose any rational
degree-two place $P$ (there are three). If $L$ is any rational two-torsion line bundle,
$\mathcal O_Y(2P)\otimes L$ is a rational degree-four line bundle. The rationality of the line
bundle follows from finite-field descent (trivial Brauer obstruction). Riemann--Roch gives a
nonzero rational section because $4+1-4=1$. Thus there is an effective rational divisor $D$
with $[D]=[2P]+L$, and $2D\sim4P$. Distinct $L$ give distinct divisor classes and hence
distinct effective doubled divisors. It suffices to count all rational divisors in $|4P|$ that
are twice an effective divisor. Since there are no rational points, every rational effective
degree-four divisor has support only in degrees two and four. All its geometric points are
therefore in $\F_{81}$. This is the key finite completeness condition.

We realize $|4P|$ by quadratic sections of the canonical embedding. The space $H^0(Y,2K_Y)$
has dimension nine by Riemann--Roch, and is represented by the nine degree-two monomials not
divisible by $xy$, since we take quadrics modulo the unique relation. Require a nonzero
quadric $H$ to vanish at least fourfold at both geometric points of $P$. The required orders
together impose at most eight linear conditions over $\F_3$, so such $H$ exists. Its full
divisor is $4P+R$, with $R$ rational effective of degree four, hence again supported in
$\F_{81}$. The vector space of quadrics $Q$ vanishing on $R$ is naturally isomorphic under
$Q\mapsto Q/H$ to $L(4P)$ because the divisor of the ratio satisfies
$\operatorname{div}(Q/H)+4P=\operatorname{div}(Q)-R\ge0$, and the converse is identical. As
$\deg(4P)=8>2g(Y)-2=6$, Riemann--Roch gives dimension $8+1-4=5$. Consequently there are
precisely $121$ projective rational sections to examine.

The local computation in \texttt{rr\_covers.py} uses $\F_{81}=\F_3[u]/(u^4+u+2)$ and
enumerates all 82 rational points of $Y$ in the field by its explicit two equations. The six
points fixed by ninth-power Frobenius give the three degree-two places. Choose one point and
its third-power conjugate for $P$. At each point normalize a nonzero projective coordinate to
one. Smoothness of the complete intersection guarantees an invertible $2\times2$ minor of the
gradients of the quadric and cubic in the other three coordinates. Use the remaining free
coordinate as the uniformizer (add $t$ to its initial value), and solve recursively for the
other two to precision sixteen by that fixed nonsingular linear system. At order $j$ the
yet-unknown coefficients occur through exactly the Jacobian matrix, with known lower-order
terms. This provides local power-series expansions for all nine monomials.

To impose a vanishing order $b$ at a geometric point, set the first $b$ coefficients in the
local expansion to zero. Express each field coefficient in its four $\F_3$ digits. This gives
exact linear equations over $\F_3$ for the rational quadratic coefficients. Solve them by
modular row reduction. First obtain $H$ from the orders four at the two points of $P$, and
record $\operatorname{div}(H)$ by the lowest nonzero local coefficient at each of the 82
points. The degree sum is twelve, as checked in the program, so the full divisor is captured
and $R$ is known with multiplicities. Then use those orders of $R$ to construct the second
nullspace, of dimension five. For each of its $121$ rational projective sections, record the
local orders of $Q$. The sum is at most twelve. Retain only the sum twelve and all even
coefficients in $\operatorname{div}(Q)-R$. These include every desired doubled divisor (all
its support and that of $R$ are in $\F_{81}$). Orders at most twelve are accurately recovered
by precision sixteen. The program checks the degree bound for every section.

The following table uses the row order above. The program numbers
these models from zero.
\[
\begin{array}{c|r|r}
\toprule \text{cubic model}&\text{sections in }|4P|&\text{even effective divisors}\\\midrule
1&121&2\\2&121&4\\3&121&4\\4&121&7\\\bottomrule
\end{array}
\]
Every rational two-torsion class contributes at least one even divisor. Since all four counts
are less than eight, each quotient has rational two-rank at most two, contradicting the lower
bound. This excludes the second genus-seven spectrum and proves Theorem~\ref{unramified:main}.

To test the unramified square classes directly, observe that for an even divisor
$\operatorname{div}(Q)-R$, the function $Q/H$ has even divisor $2D-4P$. The quadratic leading
unit at each point is the ratio of the two first nonzero coefficients. Removing the even power
of the common normalized uniformizer does not change its character. Constants from $\F_3^*$
are squares over $\F_9$ and $\F_{81}$. The optional point-count part of the program verifies
that none of these classes has the required $N_2=0$ (all have $N_2=4,8$ or $12$), another
certificate of impossibility. The simpler two-rank inequality already suffices.

\section{The last genus-six spectrum and the sharp upper bound}\label{sec:sharp}
\subsection{The sharp bound}
Theorem~\ref{unramified:main} leaves only $P_8 Z_8^2$ in genus six. We exclude it by returning to the eight-line calculation of Section~\ref{sec:obstructions}.
\begin{theorem}\label{sharp:main}
If $2J_C(\F_3)=0$, then $g(C)\le5$. The bound is best possible.
\end{theorem}

\subsection{A forced linear system of degree six}
Assume for contradiction that $g(C)=6$. The remaining spectrum $P_8Z_8^2$ gives
\[
 \#J_C(\F_3)=128,\qquad
 (N_1,N_2,N_3,N_4)=(0,2,24,110),
\]
where $N_m=\#C(\F_{3^m})$. Thus $C$ has a unique degree-two closed place $P$ and eight distinct degree-three closed places $Q_1,\ldots,Q_8$.

The rational two-torsion dimension is seven. The bound in Section~\ref{sec:obstructions} gives
at least $2^{7-1}-2^{6-1}=32$ rational odd theta characteristics. Choose one, say $\Theta$. It
descends to a line bundle because $\operatorname{Br}(\F_3)=0$. For any rational line bundle
$L$ of degree five, $L\otimes\Theta^{-1}$ is killed by two, so $L^2\simeq\mathcal O_C(K_C)$.
Taking $L=\mathcal O_C(P+Q_i)$ gives
\[
 2P+2Q_i\sim K_C\quad (1\le i\le8).
\]
The complete linear system $|K_C-2P|$ has degree six and contains all eight distinct doubled
divisors $2Q_i$. It is basepoint-free since their supports are disjoint. Its dimension $r$ is
at least two because a pencil over $\F_3$ has only four rational members. It induces a
separable map to the normalization $Y$ of its nondegenerate projective image. Separability
follows because the ratio of sections cutting out two different doubled places has a valuation
two, which is not divisible by characteristic three.

Write $d$ for the degree of this map. A nondegenerate image in $\mathbb P^r$ has degree at
least $r$, so $d\in\{1,2,3\}$ and the degree of the image is $6/d$. Suppose $d=2$. The image
has degree three and genus of its normalization at most one by Castelnuovo's bound. For each
$Q_i$ its double is the entire pullback of a hyperplane section, so the hyperplane divisor on
$Y$ is supported at one place $R_i$ and the entire fiber of $R_i$ has support $Q_i$. Thus
\[
 d=e_i\,\frac{\deg Q_i}{\deg R_i},\qquad e_i\mid2,
\]
where $e_i$ is the ramification index. The image degree $\deg R_i$ is one or three, and when
$d=2$ necessarily $\deg R_i=3,e_i=2$. Each of the eight degree-three places is ramified,
giving geometric ramification contribution at least $24$. But Riemann--Hurwitz gives at most
$2g(C)-2+2d=14$, impossible. If $d=3$, the same formula gives $\deg R_i=1,e_i=1$ for all
eight, since $e_i=3$ is forbidden by the multiplicity two. The image is a conic, with exactly
four rational points over $\F_3$ (a nondegenerate integral degree-two plane curve is a smooth
conic over the finite field). Each of the eight distinct $Q_i$ would be the entire inert fiber
at a different rational point of the conic, again impossible. Hence $d=1$. If $r\ge3$,
Castelnuovo's bound for a degree-six nondegenerate curve gives normalized genus at most four.
Therefore $r=2$ and the model is a geometrically integral plane sextic $X$ with normalization
$C$.

The eight lines cutting out $2Q_i$ have disjoint pullback supports, so their pairwise
intersection points lie off $X$. The total geometric delta invariant of $X$ is $10-6=4$. As in
Section~\ref{sec:obstructions}, each restriction of the sextic to a chosen line is a scalar
times an irreducible cubic square or a sixth power of a linear form. A sixth power requires a
rational singular point with at least three geometric branches, contributing at least three to
the delta invariant. Two such points would contribute at least six, so there is at most one
such line. The scalars coincide by evaluation at pairwise intersections and can be normalized
to one.

\subsection{Exact eight-line exclusion}
The eight-line conditions are precisely those enumerated in Section~\ref{sec:obstructions}.
For the three orbits of eight-element subsets of rational lines, the script
\texttt{sextic8.py} gives $1062$, $1180$ and $2498$ compatible sextics. We start with all
$4740$ forms, including any singular or reducible ones, and apply the conditions specific to
genus six.

For a geometrically integral plane curve with normalization $C$, the total point-count
discrepancy over any extension is bounded by the sum of geometric delta invariants. At a
singular rational point the number of rational points of the normalization above it is between
zero and the number $b$ of geometric branches. The absolute change is at most $\max(1,b-1)$,
bounded by the local delta invariant. Nonrational singular points contribute neither to the
point count of the plane curve nor to that of its normalization over the field in question.
Hence in our case
\[
 \bigl|\# X(\F_{3^m})-N_m(C)\bigr|\le4\qquad(m\ge1).
\]
Moreover every nonsingular rational plane point lifts uniquely to the normalization. Since
$N_1(C)=0$ and $N_2(C)=2$, the plane model can have no smooth $\F_3$-point and at most two
smooth $\F_9$-points. Its $\F_9$ total point count is at most six.

Apply these conditions to the 4740 enumerated sextics, with exact evaluation over
$\F_3,\F_9,\F_{27},\F_{81}$ and all three formal partial derivatives for the smooth point
tests. The fields are represented explicitly by monic irreducible polynomials, with finite
multiplication tables verified as fields. The matrix products on field digits use integer
arithmetic with entries at most two and length 28, so no overflow or numerical approximation
occurs. The table records the counts from \texttt{sextic8\_counts.py}.
\[
\begin{array}{l|r}
\toprule\text{necessary condition}&\text{remaining sextics}\\\midrule
\text{eight contact lines}&4740\\
\text{no smooth }\F_3\text{-point, total count at most four}&3760\\
\text{at most six total and two smooth }\F_9\text{-points}&1906\\
\text{total }\F_{27}\text{ count between }20\text{ and }28&6\\
\text{total }\F_{81}\text{ count between }106\text{ and }114&0\\\bottomrule
\end{array}
\]
All six intermediate sextics have 24 smooth points over $\F_{27}$ and exactly 38 points over
$\F_{81}$. This lies outside $[106,114]$, so none can have the required normalization. This
excludes genus six and proves $g(C)\le5$. Section~\ref{sec:cyclic} constructs an example
attaining the bound, completing the proof of Theorem~\ref{sharp:main}.

\section{A genus-five example attaining the bound}\label{sec:cyclic}
\subsection{A cyclic cubic cover}
\begin{theorem}\label{cyclic:main}
Let $C$ be the smooth projective model over $\F_3$ of
\[
 y^2=x^3-x^2-1,\qquad z^3-z=\frac{x^3+1}{y}+1.
\]
Then $C$ has genus five, Frobenius polynomial
\[
 (X^2-2X+3)(X^4-X^3-2X^2-3X+9)^2,
\]
and $J_C(\F_3)\simeq(\Z/2\Z)^5$. Changing the final constant in the
Artin--Schreier equation from $1$ to $-1$ gives an isomorphic curve.
\end{theorem}

The polynomial determines the group order $32$. To determine the group
structure, we exhibit $19$ distinct rational theta characteristics using
rational canonical sections. For the general use of canonical hyperplanes
to compute two-torsion, see Lupoian~\cite{lupoian}.

\subsection{Genus and canonical sections}
Write $E$ for the elliptic curve $y^2=x^3-x^2-1$, $O$ for its point
at infinity and $T=(2,0)$ for its nonzero rational two-torsion point.
The other two zeros of $y$ form a single closed point $D$ of degree two.
Put
\[
 h_0=\frac{x-2}{y},\qquad h_1=\frac{x^2-1}{y},\qquad
 z^3-z=h_1+y+b,\qquad b\in\{1,-1\}.
\]
In characteristic three, $h_1+y=(x^3+1)/y$. Both $h_0$ and $h_1$
vanish at $T$, since $x-2$ has order two there. They have simple
poles at the two geometric points of $D$, as does $h_1+y$.

At $O$ take $t=x/y$ as a uniformizer. The identity
$t^{-2}=x-1-x^{-2}$ gives
\[
 x=t^{-2}+1+O(t^4),\qquad y=t^{-3}+t^{-1}+O(t^3).
\]
Thus $h_0=t+O(t^3)$ and $h_1=t^{-1}+O(t)$. The polar part of
$h_1+y+b$ is $t^{-3}-t^{-1}$. Replacing $z$ locally by $z'=z-t^{-1}$
removes this pole and leaves residue $b$, the same as at $T$.

The simple poles at $D$ imply geometric connectedness and total
ramification, with different exponent $2(1+1)=4$ at each geometric
point by the Artin--Schreier different formula~\cite[Prop.~3.7.8]{stichtenoth}.
The cover is unramified elsewhere. Riemann--Hurwitz gives
$2g(C)-2=8$. If $P$ is the degree-two place above $D$, the pullback
of the invariant differential $dx/y$ has divisor $4P$. A basis of
$L(4P)$ is
\[
 1,\quad h_0,\quad z-h_1,\quad h_0z,\quad x+h_1z+z^2. \tag{10.1}\label{eq:10-1}
\]
Indeed, at $P$ the pole orders of $z,h_0,h_1$ are $1,3,3$,
respectively. The only other possible poles lie over $O$. There
$z=t^{-1}+z'$ with $z'$ regular, so $z-h_1$ and $h_0z$ are regular.
In $x+h_1z+z^2$ the coefficients of $t^{-2}$ and $z't^{-1}$ both
vanish in characteristic three. Comparing the coefficients of
$z^2,z,1$ in the cubic extension and using the nonconstancy of $h_0$
proves linear independence over $\F_3$. Multiplying \eqref{eq:10-1} by the
pulled-back differential therefore gives a basis of canonical sections.

\subsection{Point counts and canonical divisors}
At each unramified point of $E(\F_{3^n})$ the number of lifts is the
number of solutions of $Z^3-Z=a$ in $\F_{3^n}$, where $a$ is the
residue after the local change of variable if needed. This number is
three if $\operatorname{Tr}_{\F_{3^n}/\F_3}(a)=0$ and zero otherwise.
Each geometric branch point defined over $\F_{3^n}$ has one lift.
For either value of $b$, direct enumeration gives
\[
\begin{array}{c|rrrrr}
 n&1&2&3&4&5\\ \hline
 N_n(C)&0&2&6&110&180
\end{array}
\]
Newton's identities and the functional equation give the polynomial of
Theorem~\ref{cyclic:main}. Evaluating it at $1$ gives
$\#J_C(\F_3)=2\cdot4^2=32$.

Since $C$ has no rational points, every rational effective divisor of
degree four is supported on places of degree two or four. Its geometric
support thus lies in $C(\F_{81})$. If $A$ is such a divisor and
$2A\sim K_C$, then $2A$ is the zero divisor of a rational canonical
section. Conversely, halving any effective rational canonical divisor
with even multiplicities gives an effective theta characteristic.
For two such halves $A,A'$ we have
\[
 A\sim A'\quad\Longleftrightarrow\quad A+A'\sim K_C,
\]
since $2A\sim K_C$. We can therefore test equivalence by looking for
$A+A'$ in the list of canonical divisors. In both tests a rational
effective divisor in the canonical linear system comes from a rational
section because it determines a Frobenius-stable line of sections.

We enumerate the $121$ points of $\mathbf P^4(\F_3)$ in the basis
\eqref{eq:10-1} and compute the vanishing order of each section at all $110$
points of $C(\F_{81})$. We use $\F_{81}=\F_3[u]/(u^4+u+2)$.
There are no points over $T$ or $O$ in this field, since the trace
of $b$ is $4b\ne0$. Two cases remain.

At an unramified point $(x_0,y_0,z_0)$ with $y_0\ne0$, put $x=x_0+t$.
Solve successively for the series $y$ and $z$ with constant terms
$y_0$ and $z_0$. The derivatives $2y_0$ and $-1$ are nonzero,
so each coefficient is uniquely determined.

At a branch point use $t=1/z$ as uniformizer. Then
\[
 y=t^3U,\qquad U=\frac{x^3+1}{1-t^2-bt^3}.
\]
The equation $t^6U^2=x^3-x^2-1$ determines $x$ recursively from its
constant term $x_0$, since the derivative of the right side at $x_0$
is $x_0\ne0$. The differential has order four. Up to a common unit
the local representatives of the five canonical sections are
\[
 t^4,\quad \frac{t(x-2)}{U},\quad t^3-\frac{t(x^2-1)}{U},
 \quad \frac{x-2}{U},\quad t^4x+\frac{x^2-1}{U}+t^2.
\]

A nonzero canonical section has zero divisor of degree eight, so
terms through $t^8$ suffice to determine every local order. The
calculations at precisions $12$ and $16$ in the accompanying
\texttt{cyclic} directory agree. The sum of the orders over the
$110$ points is eight exactly when the divisor is fully supported
there. Keeping the complete divisors, halving those with even
multiplicities and testing equivalence by sums gives
\[
\begin{array}{lr}
\toprule
\text{Projective rational sections}&121\\
\text{Divisors fully supported over }\F_{81}&46\\
\text{Effective theta halves}&28\\
\text{Classes with one representative}&16\\
\text{Classes with four representatives}&3\\
\bottomrule
\end{array}
\]

\subsection{The group structure}
Fix one of the $16+3=19$ distinct rational theta classes, say $[A_0]$.
For each of the $19$ classes $[A]$, the difference $[A-A_0]$ lies in
$J_C[2](\F_3)$ because $2A\sim K_C\sim2A_0$. These differences are
distinct. The order of $J_C[2](\F_3)$ therefore exceeds $16$ and
divides $32$, so it is $32$. This proves
$J_C(\F_3)\simeq(\Z/2\Z)^5$. Finally $(x,y,z)\mapsto(x,-y,-z)$
interchanges the two choices of $b$, completing the proof of
Theorem~\ref{cyclic:main}.

\section{Uniqueness in genus five}\label{sec:uniqueness}
\subsection{The degree-three map}
\begin{theorem}\label{uniqueness:main}
Up to $\F_3$-isomorphism, the curve of Theorem~\ref{cyclic:main} is
the unique smooth projective geometrically connected curve $C/\F_3$
of genus five satisfying $2J_C(\F_3)=0$.
\end{theorem}

Let $C$ be any such curve. Theorem~\ref{order:main} gives its real
Weil polynomial $(T-2)(T^2-T-8)^2$ and a separable map of degree
three to $E:y^2=x^3-x^2-1$. As before, $E(\F_3)=\{O,T\}$ with
$T=(2,0)$. The Weil polynomials give
\[
\begin{aligned}
 (N_1,N_2,N_3,N_4,N_5)(C)&=(0,2,6,110,180),\\
 (N_1,N_2,N_3)(E)&=(2,12,38).
\end{aligned}
\]
The different of $C\to E$ has degree eight by Riemann--Hurwitz.

Both rational places of $E$ are unramified and inert in $C$, since
every other decomposition of a cubic fiber would yield a rational
point. Together they account for all six points of $C(\F_{27})$.
Hence each of the $(38-2)/3=12$ places of degree three on $E$ must
also be unramified and inert.

There are $(12-2)/2=5$ places of degree two on $E$ and just one on
$C$. The latter lies over a degree-two place $D$ of $E$, since the
rational fibers are inert. The fiber at $D$ is either unramified of
splitting type $(1,2)$ or totally ramified. A double point and a
simple point would give two places of degree two on $C$. The other
four degree-two places of $E$ are unramified and inert.

\subsection{The quadratic discriminant cover}
Suppose the cubic extension is non-Galois. Its normal closure has
group $S_3$. The sign character defines a quadratic cover $Y\to E$.
The rational and degree-three places of $E$ split in $Y$, since
their Frobenius permutations are $3$-cycles. In particular $Y$ is
geometrically connected, as a quadratic constant extension cannot
split a rational place.

\paragraph{Total ramification at $D$.}
The different exponent $e'$ of the cubic extension at $D$ is at
least three by wild ramification. Its contribution $2e'\ge6$ leaves
no room for another branch place, whose degree would be at least
four. Thus $e'=4$. The valuation of the cubic discriminant at $D$
is even, so the associated quadratic extension is unramified there
as well as elsewhere. Indeed a quadratic extension in odd
characteristic ramifies precisely at places where its defining square
class has odd valuation. By Riemann--Hurwitz, $Y$ has genus one.
Choosing a rational point above $O$ as origin makes $Y\to E$ an
isogeny, whence $\#Y(\F_3)=\#E(\F_3)=2$. This contradicts the four
points above $O$ and $T$.

\paragraph{Splitting type $(1,2)$ at $D$.}
Every branch place now has degree at least four. Wild ramification
would contribute at least twelve to the different, so every ramified
fiber has a point of index two and a simple point. The contribution
of each such place to the different equals its degree. Its inertia
acts by a transposition, so it also ramifies in $Y$. Thus $Y\to E$
has branch divisor of degree eight and $Y$ has genus five.
Among the degree-two places of $E$, only $D$ is inert in $Y$ and
the other four split. Together with the rational and degree-three
fibers this gives
\[
 (N_1,N_2,N_3)(Y)=(4,\,4+4\cdot4,\,4+12\cdot6)=(4,20,76).
\]

These three counts contradict the Weil bounds on the individual
roots. Let $t_1,\dots,t_5$ be the roots of the real Weil polynomial
of $Y$, with multiplicity. The first three Frobenius traces give
\[
 \sum_i t_i=0,\qquad
 \sum_i(t_i^2-6)=-10,\qquad
 \sum_i(t_i^3-9t_i)=-48.
\]
Since the composition of pullback and norm on $E$ is multiplication
by two, $E$ is an isogeny factor of $J_Y$. We can therefore take
$t_5=2$. Subtracting its contribution gives
\[
 \sum_{i=1}^4t_i^2=16,\qquad \sum_{i=1}^4t_i^3=-56.
\]
But $|t_i|\le2\sqrt3$ implies
\[
 56=\left|\sum_{i=1}^4t_i^3\right|
 \le 2\sqrt3\sum_{i=1}^4t_i^2=32\sqrt3<56.
\]
This rules out the second case. The accompanying script
\texttt{discriminant.py} provides an optional check by enumeration.

It follows that the cubic cover is cyclic. A Frobenius element of
order two is then impossible, so $D$ is totally ramified. The same
different calculation as above shows that $D$ is the only branch
place and its different exponent is four.

\subsection{The Artin--Schreier family}
The local Artin--Schreier normal form~\cite[Lemma~3.7.7 and Prop.~3.7.8]{stichtenoth} gives
different exponent $2(j+1)$ for a reduced pole of order $j$.
Thus at $D$ the class has a simple polar term $a/s$ modulo
$u^3-u$ and regular terms, where $s$ is a local uniformizer and
$a\in\F_9^\times$. We construct functions on $E$ that realize all
such coefficients with no ramification elsewhere.

Write $\F_9=\F_3(i)$ with $i^2=-1$. The following points, together
with their conjugates, account for the ten nonrational points in
$E(\F_9)$. We use the same symbols for the corresponding closed places.
\[
 V_0=(0,i),\quad V_1=(1,i),\quad
 L_+=(i,1+i),\quad L_-=(i,-1-i),\quad L_0=(1+i,0).
\]
For $D=V_a$ with $a=0,1$, take
\[
 h_0=\frac{1}{x-a},\qquad h_1=\frac{y}{x-a}.
\]
The coefficients of the simple poles with respect to $s=x-a$ are
$1$ and $i$, a basis of $\F_9$ over $\F_3$.

For $D=L_m$ with $m=1,-1,0$ (writing $L_{\pm}$ for $L_{\pm1}$),
put $\ell=y-m(x+1)$ and take
\[
 h_0=\frac{x-2}{\ell},\qquad h_1=\frac{x^2-1}{\ell}.
\]
The line $\ell=0$ meets $E$ in three distinct geometric points,
namely $T$ and the conjugate pair forming $D$. At $T$ both
numerators vanish to order at least two and the denominator has a
simple zero. At $D$ the ratio of the leading coefficients is
$x(D)+2\notin\F_3$, since $x^2-1=(x-2)(x+2)$ in $\F_3[x]$.
Thus the simple polar coefficients again form a basis.

Replacing $h_1$ by $h_1+y$ preserves its polar coefficient at $D$.
At $O$ the expansions in Section~\ref{sec:cyclic} give $h_0=O(t)$
and $h_1=t^{-1}+\lambda+O(t)$, where $\lambda=0$ for $V_a$ and
$\lambda=m$ for $L_m$. Hence $h_1+y$ has polar part
$t^{-3}-t^{-1}$, removable by a local Artin--Schreier change of
variable. The adjusted residue is $\lambda$.

Every cover under consideration therefore has an equation
\[
 z^3-z=c h_0+d(h_1+y)+b,\qquad
 (c,d)\in\F_3^2\setminus\{(0,0)\},\quad b\in\F_3.
\]
Indeed, subtracting the unique combination with the prescribed
polar coefficient leaves an everywhere unramified Artin--Schreier
class. Such a class is constant. To see this, suppose its
$\Z/3\Z$-torsor over $E$ were geometrically connected. It would
have genus one by Riemann--Hurwitz and a rational point by the
Hasse bound. Choosing this point and its image as origins makes
the map an isogeny, so the covering curve has two rational points.
The three deck transformations defined over $\F_3$ act freely on
these points, a contradiction. The torsor is therefore geometrically
trivial, hence comes from a torsor over $\F_3$ and is represented
by a constant $b$.

\clearpage
\paragraph{The trace test over $\F_9$.}
There are $5\cdot8\cdot3=120$ presentations. The two geometric
points over $D$ already account for $N_2(C)=2$, so no other
point of $E(\F_9)$ can lift to $C(\F_9)$. Put
$\rho(a+bi)=a$ for $a,b\in\F_3$. This is half the field trace.
For each unramified base point $Q$ write
\[
 (A,B)=\bigl(\rho(h_0(Q)),\,\rho((h_1+y)(Q))\bigr),
\]
using the adjusted residue $\lambda$ at $O$. The condition for no
lift is $cA+dB+b\ne0$. Conjugate points give the same pair.
Direct substitution gives the following table, with a dash for
a branch point. For example, when $D=V_0$ and $Q=L_+$, we have
$h_0(Q)=-i$ and $(h_1+y)(Q)=(1+i)/i+1+i=-1$.
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{c|ccccccc}
 D\backslash Q &O&T&V_0&V_1&L_+&L_-&L_0\\ \hline
 V_0 &(0,0)&(-1,0)&-& (1,0)&(0,-1)&(0,1)&(-1,0)\\
 V_1 &(0,0)&(1,0)&(-1,0)&-&(1,1)&(1,-1)&(0,0)\\
 L_+ &(0,1)&(0,0)&(1,-1)&(1,0)&-&(1,1)&(-1,0)\\
 L_- &(0,-1)&(0,0)&(-1,1)&(-1,0)&(-1,-1)&-&(1,0)\\
 L_0 &(0,0)&(0,0)&(0,0)&(0,0)&(1,0)&(-1,0)&-
\end{array}
\]
Every row contains $(0,0),(1,0),(-1,0)$. Thus $b,b+c,b-c$ must
all be nonzero in $\F_3$, forcing $b\ne0$ and $c=0$. Now $d\ne0$.
In each of the first four rows $B$ takes both values $1$ and $-1$,
so some entry has $dB+b=0$. Only the last row remains, giving
exactly four presentations
\[
 D=L_0,\qquad \ell=y,\qquad c=0,\qquad d,b\in\{1,-1\}.
\]
The script \texttt{cyclic.py} in the \texttt{uniqueness} directory
checks the same four presentations by point counts.

Here $h_1+y=(x^3+1)/y$. Replacing $z$ by $-z$ changes $(d,b)$ to
$(-d,-b)$, so we can take $d=1$. The isomorphism of
Theorem~\ref{cyclic:main} identifies the two remaining choices of
$b$. This proves Theorem~\ref{uniqueness:main}.

Combining uniqueness with the bound of Theorem~\ref{sharp:main}
and the lists in Sections~\ref{sec:low} and~\ref{sec:four} gives
$3,5,3,1,1$ isomorphism classes in genera one through five,
respectively, and none in larger genus. This completes the proof
of Theorem~\ref{thm:main}.

\clearpage
\section{Reproducibility and methodology}\label{sec:replay}
The source archive contains \texttt{main.tex} and an \texttt{anc/}
directory. The file \texttt{anc/stages.json} lists the programs in execution
order within each directory, paired with their expected output logs.
The checks use finite-field arithmetic, integer counts and exact polynomial
or lattice operations.

\begin{center}
\small
\begin{tabular}{cll}
\toprule
Section&Directory under \texttt{anc/}&Calculation\\
\midrule
2&\texttt{spectra}&Cyclotomic sieve, 59 spectra, genus-ten exclusion\\
3&\texttt{low}&Branch cycles, elliptic curves, quartics and bitangents\\
4&\texttt{four}&Canonical models and tritangent planes\\
5&\texttt{obstructions}&Projectors, odd theta counts and eight lines\\
6&\texttt{order}&Frobenius order, double covers and contact divisors\\
7&\texttt{ramified}&Branch divisors and twists in genera six to nine\\
8&\texttt{unramified}&Genus-four quotients and their double covers\\
9&\texttt{sharp}&Plane sextics through the degree-four point test\\
10&\texttt{cyclic}&Point counts and 19 rational theta classes\\
11&\texttt{uniqueness}&Optional discriminant and cyclic cover checks\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Replay.}
From the directory containing \texttt{main.tex}, run
\begin{center}
\verb|python3 anc/replay.py --jobs 4|
\end{center}
with assertions enabled. The tested environment was Python~3.11.4,
NumPy~1.24.3 and SymPy~1.11.1. The programs require no network access.
The runner uses temporary copies and compares the regenerated
outputs with the archived files. A full run checks 39 program executions,
42 output files including three candidate lists, and ten pairs of
matching files shared between stages. See \texttt{anc/guide.json} for details.

To check just Section~\ref{sec:order}, add \verb|--stage order|.
In particular, \texttt{quotient\_check.py} enumerates the hyperelliptic
quotients before imposing any condition on their two-torsion and tests
the twists over $Y_b$. The file \texttt{unram\_hyper5.py} handles $Y_h$.
The computations in Section~\ref{sec:uniqueness} can be omitted when
following the moment bound and trace table in the text.

\paragraph{Use of AI and computational tools.}
This paper revises an AI-assisted working manuscript and its computation
archive. OpenAI's Codex (GPT-6) was used to compare the manuscript with earlier
work, revise proofs and exposition, develop the additional quotient
calculation in Section~\ref{sec:order}, and simplify the arguments in
Sections~\ref{sec:cyclic} and~\ref{sec:uniqueness}. It also prepared and
ran the Python checks and assembled the \LaTeX{} source. The replay
checks agreement with the recorded computations. The geometric
reductions and the exhaustiveness arguments require separate mathematical
verification.

\clearpage
\phantomsection

\end{document}